\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{posblue}{HTML}{1F5AA6}
\definecolor{posbluefill}{HTML}{DCEAF7}
\definecolor{negamber}{HTML}{B8560C}
\definecolor{negamberfill}{HTML}{FDECE0}
\definecolor{normred}{HTML}{A62626}
\definecolor{normredfill}{HTML}{F8E4E2}
\definecolor{midgray}{HTML}{6E757C}
\definecolor{inkdark}{HTML}{1E242B}

\newcommand{\papertitle}{Sign Reversal of Feynman-Cycle Winding Drag\\[0.14em]
  Inside the Three-Dimensional Bose--Hubbard Superfluid}
\newcommand{\pdfpapertitle}{Sign Reversal of Feynman-Cycle Winding Drag Inside the Three-Dimensional Bose-Hubbard Superfluid}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{January 4, 2027}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Sign reversal of Feynman-cycle winding drag inside the three-dimensional Bose-Hubbard superfluid and cycle-resolved winding covariances},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{bhthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{bhrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{bhthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{bhrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.34\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{6.5mm}%
    \setlength{\rightmargin}{6.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.01}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.28\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\bj}{\boldsymbol j}
\newcommand{\bp}{\boldsymbol p}
\newcommand{\cC}{\mathcal C}

\newcommand{\cE}{\mathcal E}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.2pt}{15.2pt}\selectfont\papertitle\par}
  \vspace{0.32\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.10\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.10\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
We prove that increasing on-site repulsion reverses the sign of winding correlations between distinct macroscopic Feynman cycles strictly inside the superfluid phase of the three-dimensional soft-core Bose--Hubbard model at unit filling. In Feynman's path-integral representation on a periodic cubic torus of side \(L\), the Pollock--Ceperley superfluid stiffness \(Y_L = \E[W^2]/(\beta L)\) (from the total axis winding \(W = \sum_{\cC} W_{\cC}\)) splits into an intra-cycle part and an inter-cycle cross-winding term defining the single-species exchange drag \(D_L = \E[\sum_{\cC \ne \cC'} W_{\cC} W_{\cC'}]/(\beta L) = (Y_L - K_L)/2\) over ordered distinct pairs, with counterflow coefficient \(K_L = Y_L - 2D_L\). As an equilibrium single-species counterpart of two-component Andreev--Bashkin drag, \(D_L\) vanishes in the ideal gas and turns negative in the strong-coupling Mott regime with active superexchange, where inter-cycle correlations suppress total winding fluctuations. For the canonical single-orbital three-dimensional Bose--Hubbard model (\(N = L^3\), arbitrary integer \(L \ge 3\), unrestricted site occupation), sweeping only the dimensionless repulsion \(g = U/t\) at fixed low positive temperatures (along a sequence \(\beta_n t \to \infty\)) yields an ordered interval \([w, r)\) on which the thermodynamic superfluid stiffness \(Y(g)\), counterflow coefficient \(K(g)\), and one-body long-range order \(m(g)^2\) all stay strictly positive (with \(w > 0\) chosen arbitrarily small before the temperature sequence). Across \([w, r)\), the thermodynamic exchange drag \(D(g) = (Y(g) - K(g))/2\) crosses from positive winding correlations at weak coupling (\(D(w)/t \ge c > 0\) uniformly in temperature), through an interior zero (\(D(z) = 0\), \(Y = K > 0\)), to strictly negative superfluid drag (\(D(g) < 0\), \(0 < Y < K\)) on a subinterval approaching the disappearance of one-body order at \(m(r) = 0\) (and across an open region of the \((\beta t, g)\) plane), separate from a strong-coupling normal interval with \(Y = 0\) and \(D = -K/2 < 0\). Moreover, on any compact positive coupling interval at sufficiently low fixed temperature, the macroscopic cycle mass fraction concentrates around a continuous \(\theta(g) \in (0, 1)\), ranked macroscopic cycle lengths obey the scaled Poisson--Dirichlet law \(\theta(g)\,\PD(1)\) in \(\ell^1\) bounded Lipschitz distance, and for any fixed number \(k\) of distinct cycles with prescribed macroscopic integer lengths \(\bj = (j_1, \dots, j_k)\) and normalized shares \(p_a = j_a/(\theta(g) L^3)\) in any fixed compact subset of the open \(k\)-simplex, their ordered count \(A_{\bj}\) and cycle-resolved winding covariance \(B_{ad} = \E[\sum^* W_{\cC_a} W_{\cC_d}]/(\beta L\,\E[A_{\bj}])\) satisfy \((\E A_{\bj})\prod_a j_a \to 1\) and \(B_{ad} = K(g)\delta_{ad} p_a + (Y_L(g) - K(g)) p_a p_d + o(1)\) uniformly (with \(Y_L \to Y(g)\) in the ordered and normal intervals). Macroscopic Feynman cycles thus exhibit an equilibrium winding covariance structure analogous to a multicomponent superfluid, whose rank-one inter-cycle term \((Y - K)p_a p_d = 2D p_a p_d\) spans positive co-winding, vanishing cross-covariance, negative superfluid drag, and total-winding cancellation. The main results have been formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

In Feynman's worldline formulation of equilibrium bosonic statistical mechanics~\cite{Feynman1953,Ginibre1965}, the canonical partition function at inverse temperature \(\beta > 0\) is a positive sum over imaginary-time trajectories closed across the thermal period by a permutation \(\sigma \in S_N\) of the \(N\) identical particles. On a three-dimensional periodic simple cubic torus \(\Lambda_L = (\Z/L\Z)^3\), each cycle \(\cC\) of \(\sigma\) carries an integer torus winding vector \(W_{\cC} \in \Z^3\), and the total winding \(W = \sum_{\cC} W_{\cC}\) determines the equilibrium superfluid stiffness (helicity modulus~\cite{Fisher1973,Rousseau2014}) through the Pollock--Ceperley relation~\cite{Pollock1987,Ceperley1995}:
\begin{equation}\label{eq:intro-pc}
  Y_L(t,\beta,g,i) = \frac{1}{L}\,F_{L,i}''(0) = \frac{\E[W_i^2]}{\beta L},
\end{equation}
where \(F_{L,i}(\varphi)\) is the canonical free energy under a uniform Peierls twist \(\varphi/L\) per nearest-neighbor hop along coordinate axis \(i \in \{1,2,3\}\). Expanding the square \(W_i^2 = \sum_{\cC} W_{\cC,i}^2 + \sum_{\cC \ne \cC'} W_{\cC,i} W_{\cC',i}\) over ordered pairs of distinct permutation cycles splits the total stiffness into an intra-cycle mobility term and an inter-cycle correlation term. Equivalently, introducing the \emph{counterflow coefficient} \(K_L\) and the \emph{single-species exchange drag} \(D_L\),
\begin{equation}\label{eq:intro-YKD}
  K_L := \frac{2\,\E\!\left[\sum_{\cC} W_{\cC,i}^2\right] - \E[W_i^2]}{\beta L},
  \qquad
  D_L := \frac{\E\!\left[\sum_{\cC \ne \cC'} W_{\cC,i} W_{\cC',i}\right]}{\beta L}
       = \frac{Y_L - K_L}{2},
\end{equation}
gives the exact finite-volume decomposition \(Y_L = K_L + 2 D_L\) and \(\E[\sum_{\cC} W_{\cC,i}^2]/(\beta L) = (Y_L + K_L)/2\).

The sign of \(D_L\) probes how repulsion couples distinct macroscopic exchange cycles inside a single bosonic species. It provides a single-species equilibrium counterpart to nondissipative entrainment (the Andreev--Bashkin effect~\cite{Andreev1975,Fil2005,Nespolo2017}) in two-component superfluids, where the inter-species winding covariance \(\E[W^{(1)} W^{(2)}]/(\beta L)\) can be positive (co-flow entrainment) or negative (counterflow drag~\cite{Kuklov2003,Kuklov2004,Kaurov2005,Sellin2018,Zheng2025}). In a single-species Bose gas, two opposite limits are immediately clear:
\begin{itemize}
  \item In the noninteracting Bose gas (\(g = 0\)), different permutation cycles are statistically independent once conditioned on their lengths, and reflection symmetry enforces \(\E[W_{\cC,i}] = 0\); hence the ordered cross-winding vanishes identically (\(D_L = 0\) and \(Y_L = K_L\))~\cite{Pollock1987,Holzmann1999}.
  \item In a strong-coupling Mott regime with sufficiently large superexchange time \(2\beta t^2/U\), charge localization forces \(\E[W_i^2]\) to decay exponentially in \(L\) while virtual superexchange still drives macroscopic cycle winding \(\E[\sum_{\cC} W_{\cC,i}^2] \asymp L\)~\cite{MisakiWinding,MisakiFixedT}. Consequently, inter-cycle winding correlations collectively cancel the net current, giving \(D = -K/2 < 0\) with \(Y = 0\) (at still larger repulsion \(g \ge 2v/\log(9/7)\) for fixed \(v = \beta t\), macroscopic exchange cycles and \(K\) also vanish~\cite{MisakiFixedT}).
\end{itemize}

This contrast raises a sharp question for the standard three-dimensional soft-core Bose--Hubbard model~\cite{Fisher1989,Jaksch1998} at canonical unit filling \(N = V = L^3\) (with no local occupation cutoff):
\begin{equation}\label{eq:intro-H}
  H = -t \sum_{\langle x,y\rangle}\bigl(b_x^\dagger b_y + b_y^\dagger b_x\bigr)
      + \frac{U}{2}\sum_{x\in\Lambda_L} n_x(n_x - 1),
  \qquad t > 0,\quad g := \frac{U}{t} > 0.
\end{equation}
\emph{What is the sign of the exchange drag \(D = \lim_{L\to\infty} D_L\) inside the interacting superfluid phase itself?} One might naively guess that repulsive interactions always suppress co-moving worldlines and make \(D\) negative everywhere for \(g > 0\), or conversely that superfluidity enforces positive inter-cycle correlations up to the disappearance of condensation. Neither guess holds. In this paper we prove that at a single fixed low positive temperature, sweeping only the dimensionless repulsion \(g = U/t\) drives a \emph{sign reversal of the exchange drag strictly inside the superfluid phase}: weak repulsion induces \emph{positive} inter-cycle winding correlations (\(D > 0\), \(Y > K > 0\)), whereas stronger repulsion approaching the first loss of one-body order induces \emph{negative} exchange drag (\(D < 0\), \(0 < Y < K\)) while both superfluid stiffness and Bose--Einstein condensation remain strictly positive.

A second, closely linked question concerns the full microscopic winding statistics of macroscopic Feynman cycles. In the supercritical periodic ideal Bose gas and in suitable spatial random permutation models with asymptotically unit cycle weights, macroscopic cycle lengths normalized by their total mass obey the Poisson--Dirichlet law \(\PD(1)\)~\cite{Kingman1975,Suto1993,Suto2002,Betz2009,Betz2011,Konig2025}, with numerical support on fixed lattices~\cite{Grosskinsky2012} and \(\ell^1\) couplings to finite uniform permutations~\cite{Arratia2006}. Does the interacting three-dimensional Bose--Hubbard gas at fixed low temperature obey \(\theta\,\PD(1)\) uniformly across both the superfluid and strong-coupling regimes, and if one selects \(k\) distinct cycles of \emph{exact prescribed integer lengths} \(\bj = (j_1, \dots, j_k)\) on the macroscopic scale, what is their joint winding covariance matrix? We prove that both the expected tuple count and the \(k \times k\) winding covariance matrix obey a uniform asymptotic formula over every compact subset of the open \(k\)-simplex governed solely by \(K\) and the finite-volume stiffness \(Y_L\) (and by \(K\) and \(Y\) wherever \(Y_L \to Y\)), revealing \(Y - K = 2D\) directly as the coefficient of the rank-one inter-cycle coupling \((Y - K) p_a p_d\).

\subsection{Overview of main results}\label{subsec:intro-overview}

Unless a joint weak-coupling limit or a subsequence is explicitly specified, every thermodynamic limit in this paper fixes the physical parameters \((t, \beta, g)\) first and sends the torus side length \(L \to \infty\) through \emph{all} integers \(L \ge 3\) (with no parity restriction and no volume-dependent coupling). Our results organize into two flagship theorems proved simultaneously along a single fixed-temperature repulsion sweep (depicted in Figure~\ref{fig:sweep}):

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}[declare function={
    kf(\x) = 1.62 - 1.05*((\x - 1.95)/6.90) + 0.15*((\x - 1.95)/6.90)^2;
    sig(\u) = (\u >= 0 ? exp(-abs(\u))/(1 + exp(-abs(\u))) : 1/(1 + exp(-abs(\u))));
    yf(\x) = 0.040 + 1.91*sig(4.10*(\x - 3.7156637));
    df(\x) = 0.5*(yf(\x) - kf(\x));
  }]
  \clip (1.10,0.95) rectangle (9.20,5.65);

  \fill[posbluefill] (1.95,0.95) rectangle (2.60,5.65);
  \fill[negamberfill] (4.75,0.95) rectangle (6.15,5.65);
  \fill[normredfill] (7.65,0.95) rectangle (8.85,5.65);

  \draw[posblue,line width=0.75pt] (1.95,0.95) -- (1.95,5.65);
  \draw[inkdark,densely dashed,line width=0.75pt] (3.50,0.95) -- (3.50,5.65);
  \draw[negamber,densely dotted,line width=0.75pt] (4.75,0.95) -- (4.75,5.65);
  \draw[negamber,line width=0.8pt] (6.15,0.95) -- (6.15,5.65);
  \draw[normred,line width=0.8pt] (7.65,0.95) -- (7.65,5.65);
  \draw[normred,line width=0.8pt] (8.85,0.95) -- (8.85,5.65);

  \draw[midgray,line width=0.55pt] (1.10,2.15) -- (9.20,2.15);

  \draw[posblue,line width=1.35pt,smooth,domain=1.95:6.15,samples=70]
    plot (\x, {2.15 + 1.45*yf(\x)});
  \draw[posblue,line width=1.45pt] (7.65,2.15) -- (8.85,2.15);

  \draw[negamber,densely dashed,line width=1.25pt,smooth,domain=1.95:8.85,samples=80]
    plot (\x, {2.15 + 1.45*kf(\x)});

  \draw[inkdark,line width=1.30pt,smooth,domain=1.95:6.15,samples=70]
    plot (\x, {2.15 + 1.45*df(\x)});
  \draw[inkdark,line width=1.30pt,smooth,domain=7.65:8.85,samples=20]
    plot (\x, {2.15 - 0.725*kf(\x)});

  \draw[normred,dash dot,line width=1.10pt]
    (1.95,3.45) .. controls (3.00,3.38) and (4.20,3.05) .. (4.75,2.78)
    .. controls (5.35,2.50) and (5.82,2.28) .. (6.15,2.15);

  \fill[posblue] (1.95,{2.15 + 1.45*df(1.95)}) circle (2.0pt);
  \draw[inkdark,fill=white,line width=0.95pt] (3.50,2.15) circle (2.1pt);
  \fill[inkdark] (3.50,{2.15 + 1.45*kf(3.50)}) circle (1.8pt);
  \fill[negamber] (5.45,{2.15 + 1.45*df(5.45)}) circle (2.0pt);
  \draw[normred,fill=white,line width=0.95pt] (6.15,2.15) circle (2.0pt);

  \node[anchor=north,font=\fontsize{5.2pt}{6.0pt}\selectfont\bfseries,text=posblue,align=center]
    at (2.28,5.55) {\(D(w)\)\\[-0.5pt]\(> 0\)};
  \node[anchor=north,font=\fontsize{5.4pt}{6.3pt}\selectfont\bfseries,text=negamber,align=center]
    at (5.45,5.55) {Superfluid\\[-0.4pt]\(D < 0\)};
  \node[anchor=north,font=\fontsize{5.4pt}{6.3pt}\selectfont\bfseries,text=normred,align=center]
    at (8.25,5.55) {Normal\\[-0.4pt]\(Y = 0\)};

  \draw[posblue,line width=1.3pt] (6.30,5.25) -- (6.68,5.25);
  \node[anchor=west,font=\fontsize{5.9pt}{6.6pt}\selectfont,inner sep=0pt] at (6.74,5.25) {\(Y/t\)};
  \draw[negamber,densely dashed,line width=1.2pt] (6.30,4.90) -- (6.68,4.90);
  \node[anchor=west,font=\fontsize{5.9pt}{6.6pt}\selectfont,inner sep=0pt] at (6.74,4.90) {\(K/t\)};
  \draw[inkdark,line width=1.25pt] (6.30,4.55) -- (6.68,4.55);
  \node[anchor=west,font=\fontsize{5.9pt}{6.6pt}\selectfont,inner sep=0pt] at (6.74,4.55) {\(D/t\)};
  \draw[normred,dash dot,line width=1.1pt] (6.30,4.20) -- (6.68,4.20);
  \node[anchor=west,font=\fontsize{5.9pt}{6.6pt}\selectfont,inner sep=0pt] at (6.74,4.20) {\(m^2\)};

  \node[anchor=south,font=\fontsize{5.4pt}{6.1pt}\selectfont,text=posblue,inner sep=1pt]
    at (2.46,2.44) {\(Y > K\)};
  \node[anchor=north,font=\fontsize{5.5pt}{6.2pt}\selectfont,text=negamber,inner sep=1pt]
    at (5.45,1.25) {\(0 < Y < K\)};
  \node[anchor=north,font=\fontsize{5.6pt}{6.3pt}\selectfont,text=normred,inner sep=1pt]
    at (8.25,1.45) {\(D = -K/2\)};

  \node[anchor=north west,font=\scriptsize\bfseries,inner sep=0pt] at (1.18,5.56) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (9.20,5.65);
\foreach \tx in {1.10, 1.95, 3.50, 4.75, 6.15, 7.65, 8.85} {
  \draw[black,line width=0.55pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.55pt] (\tx,5.65) -- (\tx,5.53);
}
\foreach \ty in {1.425, 2.15, 3.60, 5.05} {
  \draw[black,line width=0.55pt] (1.10,\ty) -- (1.22,\ty);
  \draw[black,line width=0.55pt] (9.20,\ty) -- (9.08,\ty);
}
\draw[black,line width=0.4pt] (1.10,2.875) -- (1.18,2.875);
\draw[black,line width=0.4pt] (9.20,2.875) -- (9.12,2.875);
\draw[black,line width=0.4pt] (1.10,4.325) -- (1.18,4.325);
\draw[black,line width=0.4pt] (9.20,4.325) -- (9.12,4.325);

\node[below=2pt,font=\scriptsize] at (1.10,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize,text=posblue] at (1.95,0.95) {\(w\)};
\node[below=2pt,font=\scriptsize,text=inkdark] at (3.50,0.95) {\(z\)};
\node[below=2pt,font=\scriptsize,text=negamber] at (4.75,0.95) {\(p\)};
\node[below=2pt,font=\scriptsize,text=normred] at (6.15,0.95) {\(r\)};
\node[below=2pt,font=\scriptsize,text=normred] at (7.65,0.95) {\(h\)};
\node[below=2pt,font=\scriptsize,text=normred] at (8.85,0.95) {\(h{+}1\)};
\node[font=\footnotesize] at (5.15,0.12) {Dimensionless repulsion \(g = U/t\) (schematic scale, fixed \(\beta t = v_n\))};

\node[left=2pt,font=\scriptsize] at (1.10,1.425) {\(-0.5\)};
\node[left=2pt,font=\scriptsize] at (1.10,2.15) {\(0\)};
\node[left=2pt,font=\scriptsize] at (1.10,3.60) {\(1\)};
\node[left=2pt,font=\scriptsize] at (1.10,5.05) {\(2\)};
\node[rotate=90,font=\footnotesize] at (0.04,3.30) {Thermodynamic observables};

\node[anchor=north west,font=\scriptsize\bfseries,inner sep=0pt] at (9.85,5.60) {(b)};

\node[anchor=west,font=\fontsize{6.4pt}{7.2pt}\selectfont\bfseries,text=posblue]
  at (10.35,5.42) {Weak coupling (\(g = w\)): \(D > 0\)};
\fill[posbluefill] (10.05,3.78) rectangle (15.05,5.16);
\draw[midgray,densely dotted,line width=0.65pt] (12.55,3.78) -- (12.55,5.16);
\node[anchor=south,font=\fontsize{5.2pt}{5.8pt}\selectfont,text=midgray,fill=posbluefill,inner sep=1pt]
  at (12.55,4.88) {seam};
\draw[posblue,line width=1.2pt,->]
  (10.28,4.66) .. controls (11.10,4.84) and (11.92,4.52) .. (12.55,4.66)
  .. controls (13.20,4.80) and (14.02,4.54) .. (14.82,4.66);
\draw[posblue,densely dashed,line width=1.1pt,->]
  (10.28,4.12) .. controls (11.10,3.96) and (11.92,4.28) .. (12.55,4.14)
  .. controls (13.20,4.00) and (14.02,4.26) .. (14.82,4.12);
\fill[posblue] (10.28,4.66) circle (1.6pt);
\draw[posblue,fill=white,line width=0.8pt] (10.28,4.12) circle (1.6pt);
\node[anchor=west,font=\fontsize{5.6pt}{6.3pt}\selectfont,text=posblue]
  at (10.10,3.56) {\(W_{\cC}, W_{\cC'} > 0\)};
\node[anchor=east,font=\fontsize{5.5pt}{6.2pt}\selectfont,text=inkdark]
  at (15.05,3.56) {\(B_{12} = 2Dp_1p_2 + o(1) > 0\)};

\node[anchor=west,font=\fontsize{6.2pt}{7.0pt}\selectfont\bfseries,text=negamber]
  at (10.05,2.92) {Near order loss (\(g \in [p,r)\)): \(D < 0\)};
\fill[negamberfill] (10.05,1.28) rectangle (15.05,2.66);
\draw[midgray,densely dotted,line width=0.65pt] (12.55,1.28) -- (12.55,2.66);
\node[anchor=south,font=\fontsize{5.2pt}{5.8pt}\selectfont,text=midgray,fill=negamberfill,inner sep=1pt]
  at (12.55,2.38) {seam};
\draw[negamber,line width=1.2pt,->]
  (10.28,2.16) .. controls (11.10,2.34) and (11.92,2.02) .. (12.55,2.16)
  .. controls (13.20,2.30) and (14.02,2.04) .. (14.82,2.16);
\draw[inkdark,densely dashed,line width=1.1pt,<-]
  (10.28,1.62) .. controls (11.10,1.46) and (11.92,1.78) .. (12.55,1.64)
  .. controls (13.20,1.50) and (14.02,1.76) .. (14.82,1.62);
\fill[negamber] (10.28,2.16) circle (1.6pt);
\draw[inkdark,fill=white,line width=0.8pt] (14.82,1.62) circle (1.6pt);
\node[anchor=west,font=\fontsize{5.0pt}{5.8pt}\selectfont,text=negamber]
  at (10.02,1.06) {\(W_{\cC} > 0, W_{\cC'} < 0\)};
\node[anchor=east,font=\fontsize{5.0pt}{5.8pt}\selectfont,text=inkdark]
  at (15.10,1.06) {\(B_{12} = 2Dp_1p_2 + o(1) < 0\)};
\end{tikzpicture}
\caption{Fixed-temperature exchange-drag reversal strictly inside the three-dimensional unit-filled Bose--Hubbard superfluid. \textbf{(a)}~Schematic profiles along a single cold isotherm \(\beta t = v_n\) (Theorems~\ref{thm:reversal} and~\ref{thm:sweep}). Across the ordered interval \([w, r)\), the limiting superfluid stiffness \(Y/t\) (solid blue), counterflow coefficient \(K/t\) (dashed amber), and one-body condensate density \(m^2\) (dash-dotted red) remain strictly positive, while the exchange drag \(D/t = (Y - K)/(2t)\) (solid dark curve) reverses sign from \(D(w)/t \ge c > 0\) through an interior zero \(D(z) = 0\) (\(Y(z) = K(z) > 0\), open circle) to \(D/t \le -(15/32)v_n^{-\varepsilon} < 0\) throughout \([p, r)\) (shaded amber), with at least one point belonging to an open negative-drag region \(U \subset (0,\infty)^2\). One-body order first vanishes at \(r\) (\(m(r) = 0\)), and \(Y = 0\) on the separate deep normal interval \([h, h+1]\) (shaded red; Theorem~\ref{thm:reversal} establishes \(Y = 0\) already on \([d, d+2]\) with \(h = d+1\)). Interpolating curves and shaded sign regions between points established by the theorem (including the depiction of a single crossing \(z\)) are schematic, as uniqueness of \(z\) and monotonicity on \((w, p)\) are not proved, and ordinary convergence of \(Y_L\) is not established on \([r, d)\). \textbf{(b)}~Schematic of distinct macroscopic cycle seam crossings for prescribed lengths \((p_1, p_2) \in \Delta_2(\delta)\) away from the simplex boundary: at fixed weak coupling \(g = w\), the length-conditioned covariance satisfies \(B_{12} = 2Dp_1p_2 + o(1) > 0\) (positive inter-cycle winding correlation), whereas near the disappearance of one-body order (\(g \in [p, r)\)) it reverses to \(B_{12} = 2Dp_1p_2 + o(1) < 0\) while \(Y > 0\) persists.}
\label{fig:sweep}
\end{figure}

\begin{enumerate}
  \item \emph{Fixed-temperature exchange-drag sign reversal inside the superfluid phase (Theorem~\ref{thm:reversal}).}
  Fix any hopping \(t > 0\), any tolerance \(\eta > 0\), any \(\tau > 0\), and any exponent \(0 < \varepsilon < 1/4800\). First, there exist a \emph{fixed} weak coupling \(w \in (0, \eta)\) and a temperature-independent constant \(c > 0\) chosen \emph{before} the inverse temperature, together with an unbounded sequence \(v_n \to \infty\) and an open negative-drag set \(U \subset (0,\infty)^2\). For every sufficiently large \(n\), setting the single finite inverse temperature \(\beta = v_n / t\) yields couplings \(0 < w < z < p < r \le d := 1536\,\ee^{131}\) such that on the ordered interval \([w, r)\) the total stiffness \(Y(g) > 0\), counterflow coefficient \(K(g) > 0\), and long-distance one-body correlation \(m(g)^2 = \lim_{\abs{x}\to\infty}\lim_{L\to\infty}\langle b_0^\dagger b_x\rangle > 0\) are all strictly positive (with \(Y_L \to Y\) and \(K_L \to K\) along all integer sides to continuous functions of \(g\), uniformly on every \([w, q] \subset [w, r)\)), while
  \begin{equation}\label{eq:intro-reversal}
    \frac{D(w)}{t} \ge c > 0,
    \quad
    D(z) = 0 \;\;(Y(z) = K(z) > 0),
    \quad
    \frac{D(g)}{t} \le -\frac{15}{32}\,v_n^{-\varepsilon} < 0 \;\;(g \in [p, r)).
  \end{equation}
  Furthermore, \((v_n, g) \in U\) for at least one \(g \in (w, r)\) (so negative superfluid drag holds on an open two-dimensional region in \((\beta t, g)\)), one-body order first vanishes at \(r\) (\(m(r) = 0\)), and on the separate strong-coupling normal band \([d, d+2]\) one has \(Y_L \to 0\), \(K \ge t v_n^{-\varepsilon} > 0\), and \(D_L \to -K/2 < 0\).

  \item \emph{Universal \(\theta\,\PD(1)\) ranked-cycle law and cycle-resolved winding covariances (Theorems~\ref{thm:cov} and~\ref{thm:sweep}).}
  Fix any compact positive coupling interval \([a, b] \subset (0, \infty)\) and take any sufficiently large fixed \(v = \beta t\). Then there exist continuous functions \(\theta \in [19/20, 1)\) and \(K > 0\) on \([a, b]\) such that: (i)~the macroscopic cycle mass fraction \(M_L / V\) (from cycles of length \(> L^2\)) concentrates around \(\theta(g)\) faster than every inverse power of \(L\); (ii)~the ranked normalized lengths of cycles strictly above \(L^2\) converge in \(\ell^1\) bounded Lipschitz distance to \(\theta(g)\) times the ranked normalized cycles of an independent uniform permutation of size \(m\), with \(L\) and \(m\) diverging independently; and (iii)~for every integer \(k \ge 0\) and every \(k\)-tuple of prescribed integer lengths \(\bj = (j_1, \dots, j_k)\), letting \(A_{\bj}\) count ordered \(k\)-tuples \((\cC_1, \dots, \cC_k)\) of distinct cycles with \(\abs{\cC_a} = j_a\) (so repeated lengths give falling factorials) and setting
  \begin{equation}\label{eq:intro-Bad}
    B_{ad} := \frac{\E\!\left[\sum^* W_{\cC_a,i} W_{\cC_d,i}\right]}{\beta L\,\E[A_{\bj}]},
    \qquad
    p_a := \frac{j_a}{s_L},
    \qquad
    s_L \in \bigl\{\theta(g) V,\; L^2 + \E[M_L]\bigr\},
  \end{equation}
  one has uniformly over all \(g \in [a, b]\), all index pairs \((a,d)\), and all integer tuples with \(\bp\) in any compact subset of the open \(k\)-simplex \(\Delta_k = \{p_a > 0,\, \sum_a p_a < 1\}\):
  \begin{equation}\label{eq:intro-cov}
    (\E A_{\bj})\prod_{a=1}^k j_a = 1 + o(1),
    \qquad
    B_{ad} = K(g)\,\delta_{ad}\,p_a + \bigl(Y_L(g) - K(g)\bigr)\,p_a p_d + o(1).
  \end{equation}
  At every coupling where \(Y_L \to Y\) (and along each corresponding subsequence \(Y_{L_m} \to y\) at fixed \(g\) elsewhere), \(Y_L\) in~\eqref{eq:intro-cov} is replaced uniformly by \(Y\) (or \(y\)). Combining both theorems on \([w, h+1]\) (with \(h = d+1\)) yields the simultaneous fixed-temperature sweep of Theorem~\ref{thm:sweep}, in which the limiting covariance formula with \(Y\) holds throughout \([w, r) \cup [h, h+1]\).
\end{enumerate}

The proof must overcome two fundamentally distinct analytic obstructions. First, establishing \(D(w) > 0\) at a \emph{fixed} weak coupling \(w > 0\) after \(L \to \infty\) is far subtler than finite-box perturbation theory: in a fixed box, \(D_L(g) = g^2 q_L(g)\) with \(q_L(0) > 0\) once the temperature is sufficiently low for that box (and we prove \(D_L / g_L^2 \to t a_v\) with \(a_v \ge c\sqrt{v}\) along any sequence \(g_L = o(L^{-9})\)), yet these perturbative windows shrink with \(L\) and do not establish positivity at fixed \(g > 0\) in the thermodynamic limit. Instead, at a sufficiently small fixed weak coupling \(w > 0\) (Section~\ref{subsec:rev-weak}), a tagged-particle current-spectrum estimate establishes a counterflow deficit \(2 - K(w)/t\) that strictly exceeds the complementary stiffness deficit \(2 - Y_L(w)/t\) obtained from a conserved trial-current construction along a sequence of compatible torus sizes tending to infinity, and the separately established ordinary thermodynamic limits of \(Y_L\) and \(K_L\) transfer the strict inequality \(D(w)/t \ge c > 0\) to \emph{all} integer side lengths. Second, recovering individual \emph{integer} cycle lengths in~\eqref{eq:intro-cov} goes well beyond cycle-length distribution or particle-sampling laws, which inherently average over macroscopic or mesoscopic windows of lengths. To deconvolve the smoothing kernel without assuming a priori regularity of the physical data, we combine smoothness under unit length shifts (using a positive density of stationary, jump-free singly occupied sites), intermediate-frequency phase cancellation across pairs of conditional exchanges (tracking marked winding shifts explicitly and recovering mixed moments by polarization), and local deconvolution that handles counts and quadratic winding weights simultaneously.

\subsection{Relation to prior work}\label{subsec:intro-prior}

This work builds directly on and goes decisively beyond four companion studies of the same three-dimensional unit-filling soft-core Bose--Hubbard model~\eqref{eq:intro-H}.
\begin{itemize}
  \item In~\cite{MisakiBEC}, weak-coupling Bose--Einstein condensation, superfluid stiffness (\(Y_L \ge (161/100)t\)), and the optical Drude weight were established on periodic cubic tori \(L \ge 3\); the present work reuses that weak-coupling stiffness lower bound but establishes continuous thermodynamic limits of \(Y_L\) and \(K_L\) across the entire ordered interval \([w, r)\), proves the strict positive-drag inequality \(Y(w) > K(w)\) at fixed weak coupling, and drives the sign reversal into the negative-drag superfluid interval \([p, r)\).
  \item In~\cite{MisakiCycles}, the coexistence of macroscopic Feynman permutation cycles with vanishing superfluid stiffness (\(Y_L \to 0\)) was proved at strong repulsion; subsequently,~\cite{MisakiWinding} established individual-cycle winding lower bounds and exponential inter-cycle counterflow cancellation (\(D_L < 0\)) in the strong-coupling Mott regime with sufficiently large superexchange time \(2\beta t^2/U\). Those results leave open the behavior of \(D_L\) inside the superfluid phase itself.
  \item In~\cite{MisakiFixedT}, sweeping \(g = U/t\) at fixed low temperature was shown to separate the upper endpoint of positive superfluid stiffness from the upper endpoint of macroscopic exchange cycles, with \(\theta\,\PD(1)\) cycle statistics for the full cycle ranking in \(\ell^p\) (\(p > 1\)) and isotropic limits \(I_L/L \to \kappa > 0\), \(J_L/L \to -\kappa\) inside the strong-coupling normal exchange band \(g \in [G, 2v/\sigma]\). The present paper advances beyond~\cite{MisakiFixedT} in three decisive directions: (i)~we resolve the \emph{interior of the superfluid phase}, proving continuous thermodynamic limits of \(Y_L, K_L, D_L\) throughout \([w, r)\) and the fixed-temperature sign reversal from \(D(w) > 0\) through \(D(z) = 0\) to \(D < 0\) on \([p, r)\) (plus an open negative-drag region in \((\beta t, g)\)); (ii)~whereas~\cite{MisakiFixedT} ranked all cycles in \(\ell^p\) (\(p > 1\)) inside the strong-coupling wedge (where full-sequence \(\ell^1\) convergence fails because \(\theta < 1\)), we establish uniform \(\ell^1\) bounded Lipschitz convergence for the ranked lengths of cycles strictly exceeding \(L^2\) across \emph{arbitrary} compact positive coupling intervals \([a, b] \subset (0,\infty)\) at sufficiently low fixed temperature; and (iii)~we resolve the counting and second-moment aspects of the exact integer-length conditioning problem raised in~\cite{MisakiFixedT} via~\eqref{eq:intro-cov} (leaving the full conditional joint winding distribution for future work).
\end{itemize}

In the wider mathematical-physics and probability literature, S\"ut\H{o}~\cite{Suto1993,Suto2002} proved the equivalence of infinite cycles and Bose--Einstein condensation in the ideal gas and recently examined infinite cycles in interacting Bose gases~\cite{Suto2024}, while K\"onig, Vogel, and Zass~\cite{Konig2025} analyzed off-diagonal long-range order, macroscopic cycles, and boundary-condition dependence in the canonical ideal Bose gas. Ueltschi~\cite{Ueltschi2006,UeltschiCycles2006} linked Feynman cycles directly to off-diagonal long-range order, Betz and Ueltschi~\cite{Betz2009,Betz2011} established Poisson--Dirichlet laws (including parameter dependence on cycle weights) for spatial random permutations, Grosskinsky, Lovisolo, and Ueltschi~\cite{Grosskinsky2012} gave numerical evidence for \(\PD(1)\) on fixed lattices, and Elboim and Peled~\cite{Elboim2019} derived local cycle-length probabilities and counting moments in Euclidean random permutations. For winding statistics conditioned on cycle lengths, two limiting extremes were known previously: in the periodic ideal Bose gas and its lattice counterpart, Sun~\cite{Sun2026} proved marked Poisson--Kingman universality with independent Gaussian winding marks given the limiting lengths (corresponding to \(D = 0\)), whereas in the three-dimensional random interchange process (where total winding vanishes identically, \(Y = 0\)),~\cite{MisakiInterchange} established coupled Brownian-bridge winding covariances \(K(\delta_{ij} p_i - p_i p_j)\) conditioned on the limiting ranked masses. Our covariance law~\eqref{eq:intro-cov} interpolates continuously between and beyond these extremes inside an interacting canonical Bose gas at exact finite-volume integer lengths. For interacting lattice bosons and loop models, Quitmann and Taggi~\cite{Quitmann2023} established macroscopic loops in a class of Bose-gas and \(O(N)\) models; for the random interchange process on \(\Z^d\), Elboim and Sly~\cite{ElboimSly} proved the existence of infinite cycles in dimensions \(d \ge 5\) at sufficiently large times, and Klippel~\cite{Klippel2026} extended this to \(d \ge 3\) and established the \(\PD(1)\) limit for macroscopic cycle lengths on finite tori (see also~\cite{Toth1993,Schramm2005,Diaconis2004,Ueltschi2013,Ioffe2020}). For the Bose--Hubbard model itself, quantum Monte Carlo studies~\cite{Capogrosso2007,Shpani2020} mapped the three-dimensional unit-filling Mott tip \(U_c/t \approx 29.34\) and lattice permutation cycles, while rigorous results on condensation, Mott localization, and static superfluid stiffness in related lattice boson models were proved by Aizenman et al.~\cite{Aizenman2004}, Fern\'andez, Fr\"ohlich, and Ueltschi~\cite{Fernandez2006}, and (in the grand-canonical Bose--Hubbard model) D'Ambrosio~\cite{DAmbrosio2026}. In two-component superfluids, nondissipative entrainment was formulated for superfluid helium mixtures by Andreev and Bashkin~\cite{Andreev1975} and for continuum Bose mixtures by Fil and Shevchenko~\cite{Fil2005} and Nespolo, Astrakharchik, and Recati~\cite{Nespolo2017}; in two-component lattice Bose--Hubbard models, paired superfluidity, supercounterfluidity, and strong-coupling drag were analyzed by Kuklov and Svistunov~\cite{Kuklov2003}, Kuklov, Prokof'ev, and Svistunov~\cite{Kuklov2004}, Kaurov, Kuklov, and Meyerovich~\cite{Kaurov2005}, and Sellin and Babaev~\cite{Sellin2018} (who also observed numerically a filling-driven sign change of inter-species drag inside a two-component lattice superfluid), while Zheng et al.~\cite{Zheng2025} recently observed counterflow superfluidity in a two-component Mott insulator via quantum-gas microscopy and spin correlations. To our knowledge, this is the first rigorous proof of an interaction-driven sign reversal of the ordered inter-cycle winding contribution strictly inside the superfluid phase of the canonical, unit-filled, three-dimensional single-component Bose--Hubbard model at fixed positive temperature, complemented by uniform local asymptotics for the counts and winding second moments of distinct cycles with prescribed macroscopic integer lengths spanning positive, zero, and negative exchange drag.

\subsection{Scope and open problems}\label{subsec:intro-scope}

We state clearly what our theorems do not claim. First, Theorems~\ref{thm:reversal} and~\ref{thm:sweep} prove the existence of a zero \(z \in (w, p)\) and identify the unique first vanishing point \(r \in (2^{-26}, 1536\,\ee^{131}]\) of the one-body order parameter \(m(g)\), but do not prove uniqueness of \(z\), absence of re-entrance of one-body order beyond \(r\), or monotonicity of \(Y(g)\), \(K(g)\), or \(D(g)\) in \(g\). Second, we do not prove that the first loss of one-body order \(m(r) = 0\) coincides with the vanishing of superfluid stiffness \(Y\) or with a Mott-insulator boundary at fixed temperature, nor that \(Y_L\) possesses an ordinary thermodynamic limit throughout the intervening interval \([r, d)\) between \(r\) and the deep normal band \([d, d+2]\). Third, all temperature and coupling thresholds are rigorous asymptotic bounds rather than sharp numerical transition curves (comparing against the quantum Monte Carlo Mott tip \(U_c/t \approx 29.34\)~\cite{Capogrosso2007} at moderate temperatures remains an interesting numerical and analytical problem). Fourth, our ranked \(\theta\,\PD(1)\) theorem is formulated via \(\ell^1\) bounded Lipschitz comparison with finite uniform permutations as \(L, m \to \infty\) independently, without constructing a separate infinite stick-breaking probability space. Finally, the exchange drag studied here is an equilibrium Euclidean path-integral statistic of a single bosonic species; direct extensions to real-time superfluid hydrodynamics or two-component Bose--Hubbard mixtures lie outside our present theorems.

A formal verification of the main results in Lean~4.36.0 is described in Appendix~\ref{app:verification}.

\section{Canonical Bose--Hubbard Model and Finite-Volume Structure}\label{sec:model}

In this section we define the canonical three-dimensional soft-core Bose--Hubbard model, its Peierls-twisted free energy, its labeled path-integral Gibbs measure, and the integer-length winding observables. We then record the exact finite-volume identities, analyticity properties, and exponential tail estimates that underpin Sections~\ref{sec:reversal} and~\ref{sec:covariances}.

\subsection{Canonical model and winding observables}\label{subsec:model-def}

For any integer side length \(L \ge 3\), let \(\Lambda_L := (\Z/L\Z)^3\) denote the periodic simple cubic torus of volume \(V := L^3\), with coordinate axes \(i \in \{1,2,3\}\) and unit translations \(x \mapsto x + e_i\) modulo \(L\). Let \(\cE_L := \Lambda_L \times \{1,2,3\} \times \{+1,-1\}\) be the set of \(6L^3\) directed nearest-neighbor edges; because \(L \ge 3\), the forward and backward orientations of each undirected bond are distinct and occur once each. Write \(\sigma_i(e) \in \{-1,0,+1\}\) for the signed step of a directed edge \(e\) projected onto axis \(i\), and write \(\chi_i(e) \in \{-1,0,+1\}\) for its signed crossing of the periodic seam connecting coordinate \(L - 1\) and coordinate \(0\) along axis \(i\).

Fix the canonical particle number to exact unit filling, \(N = V = L^3\). The bosonic Fock basis \(\Omega_L\) consists of all occupation vectors \(u : \Lambda_L \to \Nat\) satisfying \(\sum_{x\in\Lambda_L} u(x) = L^3\), with no local occupancy cutoff. Write \(e^-, e^+ \in \Lambda_L\) for the departure and arrival sites of a directed edge \(e \in \cE_L\). For hopping amplitude \(t > 0\), dimensionless on-site repulsion \(g = U/t > 0\), coordinate axis \(i \in \{1,2,3\}\), and total Peierls twist angle \(\varphi \in \R\), the canonical twisted Hamiltonian acting on \(\C^{\Omega_L}\) is
\begin{equation}\label{eq:model-Htwist}
  H_{L,i}(t, g; \varphi)
  := t g \sum_{x \in \Lambda_L} \frac{n_x(n_x - 1)}{2}
     - t \sum_{e \in \cE_L} \ee^{\ii (\varphi/L)\sigma_i(e)}\, b_{e^+}^\dagger b_{e^-},
\end{equation}
where \(b_y^\dagger b_x\) carries the standard bosonic matrix element \(\sqrt{u(x)(v(y))}\) between occupation states \(u, v \in \Omega_L\) linked by moving one particle from \(x\) to \(y\). At inverse temperature \(\beta > 0\), set \(v := \beta t > 0\) for the dimensionless inverse temperature in hopping units, write
\begin{equation}\label{eq:model-ZF}
  Z_L(t,\beta,g) := \Tr_{\Omega_L}\!\bigl(\ee^{-\beta H_{L,i}(t,g;0)}\bigr),
  \qquad
  F_{L,i}(t,\beta,g;\varphi) := -\frac{1}{\beta}\log \operatorname{Re}\Tr_{\Omega_L}\!\bigl(\ee^{-\beta H_{L,i}(t,g;\varphi)}\bigr)
\end{equation}
for the canonical partition function and twisted free energy, and denote the canonical equal-time one-body correlation function by
\begin{equation}\label{eq:model-G}
  G_L(v, g; x, y) := \frac{\Tr_{\Omega_L}\!\bigl(\ee^{-\beta H_{L,i}(t,g;0)}\,b_y^\dagger b_x\bigr)}{Z_L(t,\beta,g)},
\end{equation}
which depends on \((t,\beta,g)\) solely through \((v, g) = (\beta t, g)\).

To expose the Feynman permutation cycles and individual cycle windings, consider labeled particle configurations \(X : \{1,\dots,N\} \to \Lambda_L\) (allowing arbitrary multiple occupancy at each site) and closing permutations \(\sigma \in S_N\). Uniformizing the negative scaled Hamiltonian by adding the positive offset \(\lambda_L := \beta t g N^2\) yields a countable sample space \(\Sigma_L = \bigsqcup_{n=0}^\infty \bigl(S_N \times \Lambda_L^N \times \mathcal{W}_{L,n}\bigr)\) of finite event sequences \(w\) of length \(n\), where each step is either an idle diagonal event with nonnegative weight \(\lambda_L - \beta t g \sum_x \binom{n_x}{2}\) or a directed hop of one chosen particle label \(\ell\) along an edge \(e\) departing from its current site with rate \(\beta t\). Let \(X_n(X, w)\) denote the final labeled configuration after the \(n\) events of \(w\) in temporal order from \(X\), and let \(\omega_{t,\beta,g}(X, w)\) be the product of the event rates along those successive configurations. A history \(z = (n, (\sigma, X, w))\) contributes only when \(X_n(X, w) = X \circ \sigma\), with normalized canonical probability mass
\begin{equation}\label{eq:model-law}
  \Prob_{L,t,\beta,g}(z)
  := \frac{\ee^{-\lambda_L}}{N!\,n!\,Z_L(t,\beta,g)}\,\omega_{t,\beta,g}(X, w)\,\ind{X_n(X, w) = X \circ \sigma}.
\end{equation}
Write \(\E[\,\cdot\,] = \E_{L,t,\beta,g}[\,\cdot\,]\) for expectation under~\eqref{eq:model-law}. Because the offset cancels upon normalization and averaging over the closing permutations with \(1/N!\) projects onto the completely symmetric subspace (while summing over \(X\) computes the trace),~\eqref{eq:model-law} is an exact probability measure whose observables match the canonical bosonic trace. Notice that \(\Prob_{L,t,\beta,g}\) depends on \((t,\beta,g)\) only through \((v, g) = (\beta t, g)\), while the physical stiffnesses \(Y_L, K_L, D_L\) scale linearly in \(t\) at fixed \((v, g)\).

Let \(\mathrm{cyc}(\sigma)\) be the set of orbits (cycles) of \(\sigma \in S_N\), counting each cycle once including fixed points (singletons of length \(1\)). For a history \(z\) and any cycle \(\cC \in \mathrm{cyc}(\sigma)\), let \(\Delta_{\cC,i}(z) \in \Z\) denote the net lifted displacement (sum of signed hops \(\sigma_i\)) of all particle labels \(\ell \in \cC\) along axis \(i\), and let \(W_{\cC,i}(z) \in \Z\) denote their net signed seam crossings \(\chi_i\). The total winding, intra-cycle squared winding sum, and ordered inter-cycle cross-winding sum are
\begin{equation}\label{eq:model-sums}
\begin{gathered}
  W_i(z) := \sum_{\cC \in \mathrm{cyc}(\sigma)} W_{\cC,i}(z),
  \qquad
  I_i(z) := \sum_{\cC \in \mathrm{cyc}(\sigma)} W_{\cC,i}(z)^2, \\
  J_i(z) := \sum_{\cC \in \mathrm{cyc}(\sigma)}\sum_{\cC' \in \mathrm{cyc}(\sigma)\setminus\{\cC\}} W_{\cC,i}(z)\,W_{\cC',i}(z),
\end{gathered}
\end{equation}
and the three canonical response coefficients are
\begin{equation}\label{eq:model-YKD}
  Y_L(t,\beta,g,i) := \frac{\E[W_i^2]}{\beta L},
  \qquad
  K_L(t,\beta,g,i) := \frac{2\,\E[I_i] - \E[W_i^2]}{\beta L},
  \qquad
  D_L(t,\beta,g,i) := \frac{\E[J_i]}{\beta L}.
\end{equation}

Next we define the cycle-resolved winding observables at prescribed integer lengths. Fix an integer \(k \ge 0\) and a tuple of nonnegative integers \(\bj = (j_1, \dots, j_k) \in \Nat^k\). Call \(\bj\) \emph{admissible} in volume \(N = L^3\) if \(j_a > 0\) for every \(a \in \{1,\dots,k\}\) and \(\sum_{a=1}^k j_a \le N\). In a permutation \(\sigma \in S_N\), let \(\Pi_{\bj}(\sigma)\) be the set of all ordered \(k\)-tuples \(c = (\cC_1, \dots, \cC_k)\) of distinct cycles of \(\sigma\) such that \(\abs{\cC_a} = j_a\) for every \(a\); repeated lengths therefore contribute falling factorials. Denote the tuple count and ordered winding-product sums by
\begin{equation}\label{eq:model-tuples}
\begin{gathered}
  A_{\bj}(z) := \abs{\Pi_{\bj}(\sigma)},
  \qquad
  S_{\bj,i}^{(a)}(z) := \sum_{c \in \Pi_{\bj}(\sigma)} W_{c_a,i}(z), \\
  S_{\bj,i}^{(a,d)}(z) := \sum_{c \in \Pi_{\bj}(\sigma)} W_{c_a,i}(z)\,W_{c_d,i}(z),
\end{gathered}
\end{equation}
and define the normalized cycle-resolved winding covariance matrix by placing the count expectation outside the path average for admissible tuples (setting \(B_{ad} := 0\) by convention whenever \(\bj\) is inadmissible, so that \(\E[A_{\bj}] = 0\)):
\begin{equation}\label{eq:model-B}
  B_{ad}(L, t, \beta, g, \bj, i)
  := \begin{cases}
       \dfrac{\E[S_{\bj,i}^{(a,d)}]}{\beta L\,\E[A_{\bj}]}, & \text{if }\bj\text{ is admissible in volume }L^3,\\[8pt]
       0, & \text{otherwise.}
     \end{cases}
\end{equation}
Write \(M_L(z) := \sum_{\cC \in \mathrm{cyc}(\sigma):\,\abs{\cC} > L^2} \abs{\cC}\) for the total particle mass on cycles strictly longer than \(L^2\). Given a deterministic function \(\theta : S \to [19/20, 1]\) on a coupling set \(S \subset (0,\infty)\), consider the two deterministic denominators
\begin{equation}\label{eq:model-scales}
  s_L^{\mathrm{nom}}(g) := \theta(g) L^3,
  \qquad
  s_L^{\mathrm{mean}}(g) := L^2 + \E_{L,t,\beta,g}[M_L].
\end{equation}
For any deterministic scale \(s_L(g) > 0\), set \(p_a := j_a / s_L(g)\). For \(\delta > 0\), let
\begin{equation}\label{eq:model-simplex}
\begin{gathered}
  \Delta_k := \biggl\{\bp \in \R^k : \forall a,\, p_a > 0,\;\; \sum_{a=1}^k p_a < 1\biggr\}, \\
  \Delta_k(\delta) := \biggl\{\bp \in \R^k : \forall a,\, p_a \ge \delta,\;\; \sum_{a=1}^k p_a \le 1 - \delta\biggr\}
\end{gathered}
\end{equation}
denote the open \(k\)-simplex and its compact interior subsets, and define the limiting covariance model
\begin{equation}\label{eq:model-pred}
  \mathcal{P}_{ad}(y, \kappa; \bp) := \kappa\,\delta_{ad}\,p_a + (y - \kappa)\,p_a p_d.
\end{equation}

\subsection{Exact finite-volume identities and scale equivalence}\label{subsec:model-identities}

Our first theorem verifies that the path-integral measure~\eqref{eq:model-law} faithfully reproduces the canonical trace, integer cycle windings, and Peierls-twist free-energy curvature.

\begin{theorem}[Canonical path representation and twist curvature]\label{thm:canonical}
For every integer \(L \ge 3\), all \(t, \beta, g > 0\), and every axis \(i \in \{1,2,3\}\):
\begin{enumerate}
  \item \(Z_L(t,\beta,g) > 0\), \(\Prob_{L,t,\beta,g}(z) \ge 0\) for all \(z \in \Sigma_L\), and \(\sum_{z \in \Sigma_L} \Prob_{L,t,\beta,g}(z) = 1\).
  \item Whenever \(\Prob_{L,t,\beta,g}(z) \ne 0\), every cycle \(\cC \in \mathrm{cyc}(\sigma)\) obeys \(\Delta_{\cC,i}(z) = L\,W_{\cC,i}(z)\).
  \item The series defining \(\E[W_i^2]\), \(\E[I_i]\), and \(\E[J_i]\) are absolutely summable, and
  \begin{equation}\label{eq:canonical-split}
    \frac{Y_L(t,\beta,g,i) - K_L(t,\beta,g,i)}{2} = D_L(t,\beta,g,i).
  \end{equation}
  \item The twisted free energy \(\varphi \mapsto F_{L,i}(t,\beta,g;\varphi)\) is twice differentiable at \(\varphi = 0\) with
  \begin{equation}\label{eq:canonical-curv}
    F_{L,i}'(t,\beta,g;0) = 0,
    \qquad
    F_{L,i}''(t,\beta,g;0) = L\,Y_L(t,\beta,g,i).
  \end{equation}
\end{enumerate}
\end{theorem}

The next theorem establishes the basic positivity, symmetry, analyticity, and strict positive definiteness of the finite-volume cycle-resolved covariance matrix~\eqref{eq:model-B}, together with the interchangeability of the two deterministic denominators~\eqref{eq:model-scales} under uniform concentration in probability of \(M_L/L^3\).

\begin{theorem}[Finite-volume cycle-resolved covariances and scale equivalence]\label{thm:lengths-scales}
Fix an axis \(i \in \{1,2,3\}\) and parameters \(t, \beta > 0\).
\begin{enumerate}
  \item For every \(L \ge 3\), \(k \in \Nat\), \(g > 0\), and \(\bj \in \Nat^k\), the series defining \(\E[A_{\bj}]\), \(\E[S_{\bj,i}^{(a)}]\), and \(\E[S_{\bj,i}^{(a,d)}]\) converge absolutely. Moreover, \(\E[A_{\bj}] > 0\) if and only if \(\bj\) is admissible in volume \(L^3\), every first moment vanishes identically (\(\E[S_{\bj,i}^{(a)}] = 0\)), and \(B_{ad} = B_{da}\). Whenever \(\bj\) is admissible, each entry \(g \mapsto B_{ad}(L,t,\beta,g,\bj,i)\) is real-analytic at \(g\), and the matrix \((B_{ad})_{1 \le a,d \le k}\) is strictly positive definite: for every nonzero \(b \in \R^k\), \(\sum_{a,d=1}^k b_a B_{ad} b_d > 0\).
  \item Let \(S \subset (0,\infty)\) be compact, let \(\kappa : S \to \R\) be continuous, and let \(\theta : S \to [19/20, 1]\) satisfy uniform concentration in probability: for all \(\delta, \varepsilon > 0\) and all sufficiently large \(L\), \(\sup_{g \in S} \Prob_{L,t,\beta,g}(\abs{M_L/L^3 - \theta(g)} \ge \delta) \le \varepsilon\). Then \(s_L^{\mathrm{mean}}(g) > 0\) for all \(L \ge 1\) and \(g \in S\), and \(s_L^{\mathrm{mean}}(g)/L^3 \to \theta(g)\) uniformly on \(S\). For any \(k \in \Nat\), the uniform asymptotic law
  \begin{equation}\label{eq:model-covdef}
  \begin{gathered}
    \forall \delta, \varepsilon > 0,\;\; \exists L_0 \ge 3,\;\; \forall L \ge L_0,\;\;
    \forall g \in S,\;\; \forall \bj \in \Nat^k\text{ with }\bp = \bj/s_L(g) \in \Delta_k(\delta): \\
    \Bigl\lvert (\E A_{\bj})\prod_{a=1}^k j_a - 1\Bigr\rvert \le \varepsilon,
    \qquad
    \bigl\lvert B_{ad} - \mathcal{P}_{ad}(Y_L, \kappa(g); \bp)\bigr\rvert \le \varepsilon
  \end{gathered}
  \end{equation}
  holds for \(s_L = s_L^{\mathrm{nom}}\) if and only if it holds for \(s_L = s_L^{\mathrm{mean}}\). Whenever~\eqref{eq:model-covdef} holds and \(Y_L(t,\beta,g,i) \to y\) at some \(g \in S\), the same uniform estimate holds at \(g\) with \(Y_L\) replaced by \(y\). Finally, the sets \(\Delta_k(\delta)\) (\(\delta > 0\)) are compact subsets of \(\Delta_k\) and exhaust every compact subset \(T \subset \Delta_k\).
\end{enumerate}
\end{theorem}

\subsection{Exponential tail bounds and finite-box repulsion sweep}\label{subsec:model-bounds}

Because the model~\eqref{eq:model-Htwist} imposes no local occupation cutoff, controlling rare high-occupancy fluctuations, signed currents, and total-winding tails uniformly in \(L\) is essential. Let \(I_{x,j}(z) \in \Z\) denote the signed net hop count along the bond \((x, x + e_j)\) (summed over all particle labels) and \(A_{x,j}(z) \in \Nat\) the unsigned total hop count on that bond. For a real bond field \(f : \Lambda_L \times \{1,2,3\} \to \R\), define the linear current flux \(\Phi_f(z) := \sum_{x,j} f(x,j) I_{x,j}(z)\) and bond activity \(\mathcal{A}_f(z) := \sum_{x,j} f(x,j) A_{x,j}(z)\). For a finite site set \(S \subset \Lambda_L\), write \(n_x^{\max}(z)\) for the maximum occupation at site \(x\) over all intermediate steps along the labeled event sequence \(w\), and \(T_S(z)\) for the total number of hops incident to \(S\) (whose departure or arrival site lies in \(S\)).

\begin{proposition}[Uniform exponential bounds and one-particle cycles]\label{prop:tails}
Let \(L \ge 3\), \(t, \beta, g > 0\), and \(v = \beta t\).
\begin{enumerate}
  \item \emph{Spatial currents and activity.} If \(\abs{f(x,j)} \le 1\) everywhere, then the exponential moment \(\E[\ee^{\Phi_f}]\) is finite and
  \[
    \E[\ee^{\Phi_f}] \le \exp\!\biggl(2v\Bigl(1 + \frac{12 + g + 2/v}{g}\Bigr)\sum_{x,j} f(x,j)^2\biggr).
  \]
  If \(0 \le f(x,j) \le a\) everywhere for some \(a \ge 0\), then
  \[
    \E[\ee^{\mathcal{A}_f}] \le \exp\!\biggl(2v\Bigl(1 + \frac{6 + g + 6(\ee^a - 1) + 2/v}{g}\Bigr)\sum_{x,j} (\ee^{f(x,j)} - 1)\biggr).
  \]
  \item \emph{Winding bounds uniform in the repulsion.} For every axis \(i\) and all \(a \in \R\),
  \[
    \E[\ee^{a L W_i}] \le \exp\!\bigl(2 v L^3(\cosh a - 1)\bigr),
  \]
  and whenever \(v L^3 \ge 1\), every integer moment \(p \in \Nat\) obeys \(\E[\abs{W_i / \sqrt{v L}}^p] \le 2\ee^2 p!\).
  \item \emph{Joint bounds on maximum occupations and hopping counts.} For any \(a \ge 0\) and any subset \(S \subset \Lambda_L\), letting \(R := \ee^{3a} - 1\) and \(c(v,g,a) := v(1 + (6 + g + 6R + a/v + 2/v)/g)(12R + a/v)\),
  \[
    \E\biggl[\exp\biggl(a\sum_{x \in S} n_x^{\max} + a\,T_S\biggr)\biggr] \le \exp\bigl(c(v,g,a)\,\abs{S}\bigr).
  \]
  \item \emph{Interacting inhomogeneous diamagnetic bound.} For every real bond field \(f\),
  \[
    \E[\Phi_f^2] \le 2v \sum_{x,j} f(x,j)^2 G_L(v, g; x, x + e_j) \le 2v \sum_{x,j} f(x,j)^2.
  \]
  \item \emph{Short-range one-body lower bound.} For any \(z \in \Z^3\) with \(\max_i \abs{z_i} \le R\),
  \[
    G_L(v, g; 0, z \bmod L) \ge 1 - \frac{3}{2} R^2\Bigl(\frac{g}{2} + \frac{2}{v}\Bigr).
  \]
  \item \emph{Lower bound on the density of one-particle cycles.} Setting \(d_0(v,g) := \ee^{-(1 + v(6+g))} > 0\), the expected number of fixed points (cycles of length \(1\)) is at least \(d_0 L^3\) for all \(L \ge 3\), whence \(\E[M_L] \le (1 - d_0)L^3\) and any limiting fraction \(\theta\) of particles in long cycles obeys \(\theta(g) \le 1 - d_0(v,g) < 1\).
\end{enumerate}
\end{proposition}

Before taking the infinite-volume limit, we summarize the finite-box behavior of \(Y_L, K_L, D_L\) as functions of \(g\) together with the weak- and strong-coupling regimes (weak-coupling superfluidity from~\cite{MisakiBEC} and temperature-independent strong-coupling decay from~\cite{MisakiWinding,MisakiFixedT}).

\begin{theorem}[Finite-box analyticity and weak- and strong-coupling limits]\label{thm:finite-sweep}
Let \(t > 0\).
\begin{enumerate}
  \item \emph{Finite-box analyticity and \(O(g^2)\) onset.} For every fixed \(L \ge 3\), \(\beta > 0\), and axis \(i\), there exist real-analytic functions \(y, q : [0,\infty) \to \R\) (depending on \(L, t, \beta\)) with \(y(g) > 0\) for all \(g \ge 0\) such that for every \(g > 0\),
  \begin{equation}\label{eq:finite-g2}
    Y_L(t,\beta,g,i) = y(g),
    \qquad
    D_L(t,\beta,g,i) = g^2 q(g),
    \qquad
    K_L(t,\beta,g,i) = y(g) - 2 g^2 q(g).
  \end{equation}
  In particular, both the \(O(g^0)\) and \(O(g^1)\) terms of \(D_L\) vanish, and the set \(\{g > 0 : Y_L(t,\beta,g,i) = K_L(t,\beta,g,i)\}\) is finite.
  \item \emph{Fixed-box strong-repulsion negative drag and low-temperature reversal.} For each fixed \(L \ge 3\) and \(\beta > 0\), \(0 < Y_L < K_L\) holds for all sufficiently large \(g\). Moreover, for each fixed \(L \ge 3\), once \(\beta\) is sufficiently large (depending on \(L\)), the right quadratic coefficient satisfies \(\lim_{g \downarrow 0} D_L(t,\beta,g,i)/g^2 = c > 0\), so \(0 < K_L < Y_L\) near \(g = 0^+\), and there exist \(0 < a < z < b\) such that \(Y_L, K_L\) are strictly positive and real-analytic on \([a, b]\) with \(K_L < Y_L\) on \([a, z)\), \(Y_L(z) = K_L(z)\), and \(Y_L < K_L\) on \((z, b]\) along every axis \(i\).
  \item \emph{Weak-coupling superfluidity and strong-coupling normal regimes.} Whenever \(0 < g \le 2^{-26}\) and \(\beta t g \ge 2^{18}\), every \(L \ge 3\) and every axis \(i\) obey \(G_L(v,g;x,y) \ge 33/50\) and \((161/100)t \le Y_L \le 2t\). Whenever \(v = \beta t \ge 2^{44}\), one has \(\liminf_{L\to\infty} Y_L \ge (161/100)t\) for all \(g \in [2^{18}/v, 2^{-26}]\), whereas \(Y_L \to 0\) for all \(g \ge d := 1536\,\ee^{131}\); consequently, for every intermediate level \(a \in (0, (161/100)t)\) and all sufficiently large \(L\), there exists \(q \in (2^{-26}, d)\) with \(Y_L(q) = a\). Furthermore, there exist universal constants \(0 < a_0 < b_0\), \(d_1 > 0\), \(N_0 \ge 3\), and \(v_0 \ge 2^{44}\) such that for all \(v = \beta t \ge v_0\) and all \(g \in [a_0 v, b_0 v]\), one has \(g \ge d\), \(Y_L \to 0\), and for every \(L \ge N_0\) and every axis \(i\), \(0 < Y_L\), \(Y_L + 2 d_1/\beta \le K_L\), and \(D_L \le -d_1/\beta\).
\end{enumerate}
\end{theorem}

\begin{remark}[Why finite-box reversal does not imply the thermodynamic theorem]\label{rem:finite-trap}
In Theorem~\ref{thm:finite-sweep}(2), the inverse temperature \(\beta\) and the positive-drag neighborhoods (near \(g = 0^+\) and on \([a, z)\)) are chosen \emph{after} fixing the side length \(L\). Because the explicit perturbative positive-drag window established in Theorem~\ref{thm:weak-joint}(3) shrinks rapidly with \(L\) (with \(g = o(L^{-9})\) recovering the bulk quadratic coefficient), fixed-box estimates alone cannot establish positivity at a fixed nonzero coupling in the thermodynamic limit. Resolving this fixed-\(g\) regime is a central step of Section~\ref{sec:reversal}.
\end{remark}

\section{Exchange-Drag Sign Reversal Inside the Superfluid Phase}\label{sec:reversal}

This section establishes our first main physical theorem: at a single fixed positive temperature, increasing only the on-site repulsion reverses the thermodynamic exchange drag \(D = (Y - K)/2\) from strictly positive to strictly negative while the superfluid stiffness \(Y\), the counterflow coefficient \(K\), and the one-body condensate density \(m^2\) remain strictly positive.

\begin{theorem}[Fixed-temperature exchange-drag reversal inside the superfluid]\label{thm:reversal}
Fix any \(\tau > 0\), any \(\varepsilon \in (0, 1/4800)\), and any tolerance \(\eta > 0\). Set \(d := 1536\,\ee^{131}\). Then there exist a fixed weak coupling \(w \in (0, \eta)\), a temperature-independent constant \(c > 0\), an unbounded sequence \(v_n \to \infty\), real functions \(m, y, \kappa : (0,\infty)^2 \to \R\), and an open set \(U \subset (0,\infty)^2\) with the following properties:
\begin{enumerate}
  \item \emph{One-body long-range order.} For all \(v, g > 0\), one has \(m(v,g) \ge 0\), and there exists a thermodynamic correlation profile \(F_{v,g} : \Z^3 \to \R\) such that for every fixed displacement \(z \in \Z^3\), \(\lim_{L\to\infty} G_L(v, g; 0, z \bmod L) = F_{v,g}(z)\) along all integer side lengths \(L \ge 3\), and \(\lim_{\abs{z}\to\infty} F_{v,g}(z) = m(v,g)^2\).
  \item \emph{Open negative-drag region.} Every point \((v, g) \in U\) satisfies \(0 < y(v,g) < \kappa(v,g)\), and for all \(t, \beta > 0\) with \(\beta t = v\) and every axis \(i \in \{1,2,3\}\),
  \[
    \lim_{L\to\infty} Y_L(t,\beta,g,i) = t\,y(v,g),
    \qquad
    \lim_{L\to\infty} K_L(t,\beta,g,i) = t\,\kappa(v,g).
  \]
  \item \emph{Single fixed-temperature sweep.} For every sufficiently large \(n\), setting \(v = v_n\), one has \(v \ge 1\), \(\tau/v \le w\), and there exist couplings
  \[
    0 < w < z < p < r \le d
  \]
  such that:
  \begin{enumerate}
    \item \(m(v, g) > 0\) for every \(g \in (0, r)\) and \(m(v, r) = 0\), and there exists \(g \in (w, r)\) with \((v, g) \in U\);
    \item \(g \mapsto y(v, g)\) is continuous and strictly positive on \([w, r)\), while \(g \mapsto \kappa(v, g)\) is continuous on \([w, d + 2]\) with \(\kappa(v, g) \ge v^{-\varepsilon} > 0\) throughout \([w, d + 2]\);
    \item the dimensionless exchange drag \((y(v, g) - \kappa(v, g))/2\) reverses sign strictly inside \([w, r)\):
    \begin{equation}\label{eq:rev-signs}
    \begin{gathered}
      \frac{y(v, w) - \kappa(v, w)}{2} \ge c > 0,
      \qquad
      y(v, z) = \kappa(v, z) > 0, \\
      \frac{y(v, g) - \kappa(v, g)}{2} \le -\frac{15}{32}\,v^{-\varepsilon} < 0 \qquad (g \in [p, r));
    \end{gathered}
    \end{equation}
    \item for every hopping \(t > 0\), setting \(\beta := v/t > 0\) and fixing any axis \(i \in \{1,2,3\}\), \(K_L(t,\beta,\cdot,i) \to t\,\kappa(v,\cdot)\) uniformly on \([w, d+2]\); for every \(q \in (w, r)\), \(Y_L(t,\beta,\cdot,i) \to t\,y(v,\cdot)\) and \(D_L(t,\beta,\cdot,i) \to t(y(v,\cdot)-\kappa(v,\cdot))/2\) uniformly on \([w, q]\); at every \(g \in [w, r)\) the ordinary thermodynamic limits hold pointwise; and for every \(g \in [d, d + 2]\), \(Y_L(t,\beta,g,i) \to 0\) and \(D_L(t,\beta,g,i) \to -t\,\kappa(v,g)/2 < 0\).
  \end{enumerate}
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{thm:reversal} proceeds in three stages, presented in Subsections~\ref{subsec:rev-order}--\ref{subsec:rev-weak}: first, establishing the continuous canonical one-body order parameter \(m(v, g)\) and proving that \(Y_L/t\) vanishes quantitatively as \(m \to 0\) and \(v \to \infty\); second, constructing uniform positive lower bounds and continuous thermodynamic limits for \(K_L\) and \(Y_L\) down to \(g = \tau/v\), which produces the negative-drag superfluid interval \([p, r)\) and the open region \(U\); and third, proving the strict positive-drag inequality \(y(v_n, w) > \kappa(v_n, w)\) at a \emph{fixed} weak coupling \(w\) chosen prior to \(v_n \to \infty\), so the intermediate value theorem produces the interior zero \(z \in (w, p)\).

\subsection{Canonical local limits and stiffness bounds near order loss}\label{subsec:rev-order}

To obtain ordinary thermodynamic limits for equal-time correlations and the one-body order parameter at exact canonical unit filling \(N = L^3\) without imposing parity restrictions on \(L\), we compare the canonical ensemble against a grand-canonical ensemble tuned to unit density, with generator \(H/t + (6 - \mu) N\) and Gibbs operator \(P_N(v, g, \mu) := \exp(-v(H_N/t + (6 - \mu)N))\) in the \(N\)-particle sector. Write \(\Xi_L(v,g,\mu) := \sum_{N=0}^\infty \Tr P_N(v,g,\mu)\) for the grand partition function, \(G_{L,0}^{\mathrm{gc}}(v,g,\mu; x,y)\) for its equal-time one-body correlation, and \(G_{L,1/2}^{\mathrm{gc}}(v,g,\mu; x,y)\) for its imaginary-time midpoint correlation \(\Xi_L^{-1}\sum_{N=0}^\infty \Tr(P_{N+1}(v/2) b_x^\dagger P_N(v/2) b_y)\).

\begin{proposition}[Grand-canonical comparison at unit density and midpoint regularity]\label{prop:midpoint}
Let \(L \ge 3\) and \(v, g > 0\).
\begin{enumerate}
  \item \emph{Unique chemical potential at unit density.} For all \(\mu \in \R\), \(\Xi_L(v,g,\mu) > 0\), every sector trace is strictly positive, and all particle-number moments \(\sum_N N^p \Tr P_N\) converge. There exists a unique \(\mu = \mu_L(v,g) \in [-v^{-1}, 6 + g]\) solving \(\sum_N N \Tr P_N(v,g,\mu) = L^3\,\Xi_L(v,g,\mu)\).
  \item \emph{Half-period quadratic comparison.} At the unit-density chemical potential \(\mu = \mu_L\), one has \(G_{L,0}^{\mathrm{gc}}(x,x) = 1\), \(\abs{G_{L,1/2}^{\mathrm{gc}}(x,y)} \le 3/2\), and for every real test function \(u : \Lambda_L \to \R\), writing \(Q(K) := \sum_{x,y} u(x)u(y) K(x,y)\) and \(B := \sum_x u(x)^2\),
  \[
    0 \le Q(G_{L,0}^{\mathrm{gc}}) + \frac{B}{2} - Q(G_{L,1/2}^{\mathrm{gc}}) \le \frac{v}{4}(12 - \mu + 2g) B.
  \]
  \item \emph{Spatial gradient bounds without parity restriction.} Along every axis \(j \in \{1,2,3\}\),
  \[
  \begin{gathered}
    v \sum_{x \in \Lambda_L} \bigl(G_{L,1/2}^{\mathrm{gc}}(0, x + 2e_j) - G_{L,1/2}^{\mathrm{gc}}(0, x)\bigr)^2 \le 4, \\
    \sum_{x \in \Lambda_L} \bigl(G_{L,1/2}^{\mathrm{gc}}(0, x + e_j) - G_{L,1/2}^{\mathrm{gc}}(0, x)\bigr)^4 \le \frac{8}{v^2} + \frac{18}{v},
  \end{gathered}
  \]
  and \(\sum_{x \in \Lambda_L} \bigl(G_{L,0}^{\mathrm{gc}}(0, x) - G_{L,1/2}^{\mathrm{gc}}(0, x)\bigr)^2 \le \bigl((4+g)(1+v)\bigr)^2\).
  \item \emph{Long-range order in subsequential limits.} At least one local cluster point \(f : \Z^3 \to \R\) of the sequence \(G_{L,0}^{\mathrm{gc}}(v,g,\mu_L; 0, z \bmod L)\) exists. Every such cluster point \(f\) converges as \(\abs{z} \to \infty\) to a limit \(a \in [0, 1]\) whose cubic block averages \(\bar{f}_r := r^{-6}\sum_{p,q \in \{0,\dots,r-1\}^3} f(p-q)\) satisfy
  \[
    1 - \frac{3}{2} r^2\Bigl(\frac{g}{2} + \frac{2}{v}\Bigr) \le \bar{f}_r,
    \qquad
    \abs{\bar{f}_r - a} \le \frac{55(4+g)}{\sqrt{v r}} + \frac{2(4+g)(1+v)}{r^3}.
  \]
  In particular, whenever \(v \ge 1\), \(v g \le B\), \(\varepsilon > 0\), and \((2(B + 3 + 121(4+g))/\varepsilon)^5 \le v\), one has \(a \ge 1 - \varepsilon\).
\end{enumerate}
\end{proposition}

Passing from the unit-density grand-canonical ensemble back to the exact canonical ensemble \(N = L^3\) relies on canonical pressure convergence and matching supporting slopes of the convex limiting pressure.

\begin{theorem}[Canonical ensemble equivalence and continuous one-body order]\label{thm:neutral}
Let \(v > 0\).
\begin{enumerate}
  \item \emph{Canonical pressure and probability of the unit-filling sector.} For every \(g > 0\), the canonical pressure \(p(v,g) := \lim_{L\to\infty} L^{-3}\log Z_L(1, v, g)\) exists along all integers \(L \ge 3\), obeys \(L^{-3}\log Z_L \le p + 6v/L\), and satisfies
  \[
    \lim_{L\to\infty} \Bigl(-\frac{1}{L^3}\log\frac{\Tr P_{L^3}(v,g,\mu_L)}{\Xi_L(v,g,\mu_L)}\Bigr) = 0.
  \]
  Outside a countable exceptional set of couplings \(g\) (at fixed \(v\)) and a countable exceptional set of inverse temperatures \(v\) (at fixed \(\tau = vg\)), the canonical and unit-density grand-canonical pair-potential densities and nearest-neighbor one-body correlations, respectively, share the same thermodynamic limits.
  \item \emph{Ordinary local limits and first vanishing point.} There exist continuous correlation profiles \(g \mapsto F_v(g; z)\) on \((0,\infty)\) and a continuous order parameter \(m_v : (0,\infty) \to [0, 1]\) such that for every \(z \in \Z^3\), both \(G_L(v, g; 0, z \bmod L)\) and \(G_{L,0}^{\mathrm{gc}}(v, g, \mu_L(g); 0, z \bmod L)\) converge locally uniformly on \((0,\infty)\) to \(F_v(g; z)\), and \(\lim_{\abs{z}\to\infty} F_v(g; z) = m_v(g)^2\). For \(v \ge 1\) and \(g \ge d = 1536\,\ee^{131}\), \(m_v(g) = 0\). For \(v \ge 2^{120}\), \(m_v(g) > 4/5\) on \((0, 2^{-26}]\), and there exists a first vanishing point \(r \in (2^{-26}, d]\) with \(m_v(r) = 0\) and \(m_v(g) > 0\) for all \(g \in (0, r)\); moreover, for every \(\delta \in (0, 1/2]\) there exists \(p \in (2^{-26}, r)\) with \(m_v(p) = 3\delta/4\) and \(m_v(g) < \delta\) throughout \([p, r)\).
  \item \emph{Canonical block decay, occupation moments, and density correlations.} For \(v \ge 1\) and \(g > 0\), \(F_v(g; \cdot)\) is coordinatewise nonincreasing in \(\abs{z_i}\), its cubic block averages satisfy \(\abs{\bar{F}_r - m_v(g)^2} \le 59(13+2g) r^{-4/3} + 110(13+2g)(vr)^{-1/2}\), and for every coordinate \(i\) with \(R = 1 + \abs{z_i}\),
  \[
    0 \le F_v(g; z) - m_v(g)^2 \le \frac{531(13+2g)}{R^{4/3}} + \frac{220(13+2g)}{\sqrt{v R}}.
  \]
  At every \(v, g > 0\), \(L \ge 3\), and \(p \in \Nat\), all even local occupation moments obey \(\langle n_x^{2p+2}\rangle_{L,v,g} \le [(4 + 8(2g + 12 + v^{-1})/g)(p+1)]^{2p+2}\). The canonical density-density correlation \(\langle n_0 n_{z \bmod L}\rangle_{L,v,g}\) converges jointly in \((L, g)\) to a continuous limit \(D_v(g; z)\) satisfying \(\abs{D_v(g; z) - 1} \le F_v(g; z)^2 + \ind{z=0}\) and, for \(v \ge 1\), \(B \ge 1\), and any planar embedding \(f : \{-B,\dots,B\}^2 \to \Z^3\) with \(\max_i \abs{f(p)_i} = \max(\abs{p_1},\abs{p_2})\),
  \[
    \sum_{p \in \{-B,\dots,B\}^2} \abs{D_v(g; f(p)) - 1} \le 100\bigl(1 + (752(13+2g))^2\bigr)\Bigl(1 + \frac{B}{v} + m_v(g)^4 B^2\Bigr).
  \]
\end{enumerate}
\end{theorem}

The key link between one-body long-range order and total superfluid stiffness runs in both directions. On any compact set where \(m_v > 0\), one-body order forces a uniform positive lower bound on \(Y_L\) (providing a canonical unit-filling counterpart to D'Ambrosio's grand-canonical theorem that Bose--Einstein condensation implies positive static superfluid stiffness~\cite{DAmbrosio2026}). Conversely, near the disappearance of one-body order (\(m_v \to 0\)), controlling the low-frequency current spectral measure forces an explicit upper bound on \(\limsup_{L\to\infty} Y_L/t\). Specifically, in any real orthonormal eigenbasis \((E_p, U)\) of \(H/t\), consider the basis-independent spectral functional
\[
  \mathcal{T}_L(v,g; f)
  := Y_L(1,v,g,1)\,f(1)
     + \frac{1}{L^3}\sum_{p,q} R_L(E_p, E_q)\,f\!\Bigl(\frac{1}{1 + (E_q - E_p)^2}\Bigr)\bigl((U^{\mathsf T} J_1 U)_{pq}\bigr)^2,
\]
where \(J_1 = S_1^{\mathsf T} - S_1\) is the skew-symmetric current operator along axis \(1\) (with \(S_1 = \sum_x b_{x+e_1}^\dagger b_x\)) and \(R_L(x,y) = Z_L^{-1}(\ee^{-vx} - \ee^{-vy})/(y - x)\), extended continuously by \(v \ee^{-vx}/Z_L\) on the diagonal \(x = y\). Denoting by \(P_L^{\mathrm{can}}(v/2) := \exp(-(v/2) H_{L,1}(1,g;0))\) (equivalently \(P_{L^3}(v/2,g,6)\)) the canonical half-period heat operator in the unit-filling sector \(N = L^3\), we also write
\[
  \mathcal{H}_L(v,g)
  := \frac{v}{Z_L(1,v,g)\,L^3}\,
     \Tr\!\bigl(P_L^{\mathrm{can}}(v/2)\,J_1^{\mathsf T}\,P_L^{\mathrm{can}}(v/2)\,J_1\bigr)
\]
for the canonical imaginary-time midpoint current trace.

\begin{theorem}[Stiffness lower bounds and spectral upper bounds]\label{thm:boundary}
The following lower and upper stiffness bounds hold along all integer side lengths \(L \ge 3\).
\begin{enumerate}
  \item \emph{Positive order implies positive stiffness.} For any \(t, \beta > 0\) and any compact set \(S \subset (0,\infty)\) on which \(m_{\beta t}(g) > 0\) everywhere, there exists \(c > 0\) such that \(Y_L(t,\beta,g,i) \ge c\) uniformly for \(g \in S\) and all axes \(i\) once \(L\) is sufficiently large. In particular, for \(\beta t \ge 2^{120}\), this holds on every compact subinterval \([w, q] \subset (0, r)\) up to the first vanishing point \(r\), including intervals of arbitrarily small positive order.
  \item \emph{Current spectral measure and endpoint weight.} For every \(v > 0\) and every continuous test \(f \in C([0,1])\), \(\mathcal{T}_L(v,g; f)\) is independent of the choice of eigenbasis and converges locally uniformly on \((0,\infty)\) to a continuous limit \(A_f(g)\) (lying in \([0,2]\) whenever \(0 \le f \le 1\)). Moreover, there exist a continuous function \(A : (0,\infty) \to [0,2]\) and an upper semicontinuous function \(B : (0,\infty) \to [0,2]\) with \(0 \le B \le A \le 2\) such that \(Y_L(1,v,g,1) + \mathcal{H}_L(v,g) \to A(g)\) locally uniformly, \(\limsup_{L\to\infty} Y_L(1,v,g,i) \le B(g)\) for every axis \(i\), and \(B(g)\) is recovered as the iterated narrow-window limit
  \[
    \lim_{\delta \downarrow 0}\,\limsup_{(L, g') \to (\infty, g)}
    \bigl\lvert \mathcal{T}_L\bigl(v, g'; \ind{x \ge (1+\delta^2)^{-1}}\bigr) - B(g)\bigr\rvert = 0.
  \]
  \item \emph{Small-order upper bound on the stiffness.} For every compact interval \([a, b] \subset (0,\infty)\), there exists a constant \(C = C(a, b) > 0\) such that for all \(v \ge 1\), \(g \in [a, b]\), \(t > 0\), and every axis \(i\),
  \begin{equation}\label{eq:boundary-ceiling}
    \limsup_{L\to\infty} \frac{Y_L(t, v/t, g, i)}{t}
    \le C\bigl(v^{-1/4800} + m(v, g)^{1/2400}\bigr),
  \end{equation}
  with the same upper bound for \(\lim_{L\to\infty}(Y_L(1,v,g,1) + \mathcal{H}_L(v,g))\) and with uniform finite-volume validity \(Y_L(1,v,g,i) \le C(v^{-1/4800} + m(v,g)^{1/2400}) + \varepsilon\) for all \(g \in [a,b]\) and sufficiently large \(L\). In particular,
  \[
    \sup\bigl(\{0\} \cup \bigl\{\limsup_{L\to\infty} Y_L(t,v/t,g,i)/t : g \in [a,b],\; m(v,g) = 0,\; i \in \{1,2,3\}\bigr\}\bigr) \longrightarrow 0
  \]
  as \(v \to \infty\), and for every \(\varepsilon_0 > 0\) and sufficiently large \(v\) there exists a band \([p, r) \subset (2^{-26}, d]\) inside the positive-stiffness region on which \(\limsup_L Y_L(1,v,g,i) < \varepsilon_0\) uniformly.
\end{enumerate}
\end{theorem}

\subsection{Lower bounds on counterflow and thermodynamic limits}\label{subsec:rev-negative}

To force \(D = (Y - K)/2 < 0\) on the weakly ordered superfluid interval \([p, r)\) where \(Y/t\) is controlled by~\eqref{eq:boundary-ceiling}, we need a complementary \emph{lower} bound on the counterflow coefficient \(K_L/t\) that beats \(v^{-1/4800}\), together with ordinary thermodynamic limits for both \(K_L\) and \(Y_L\). This requires controlling multi-time local histories, particle occupancy across disjoint cubes, and sampled arcs of permutation cycles.

\begin{proposition}[Multi-time concentration and sampled cycle arcs]\label{prop:histories}
Let \(v > 0\) and \(0 < a \le b\).
\begin{enumerate}
  \item \emph{Multi-time occupation ergodicity and super-polynomial concentration.} For any ordered finite sequence of nonnegative imaginary-time increments summing to at most \(v\) and any bounded local occupation tests, the canonical multi-time expectations converge locally uniformly in \(g \in (0,\infty)\) to continuous limits, and the spatial variance of translates vanishes both for full-torus averages and for expanding-cube averages taken after the thermodynamic limit. For every compact coupling interval, every fixed bounded observable of the corresponding type, every fixed deviation width \(\delta > 0\), and (for super-polynomial decay) every fixed power of \(L^{-3}\), once \(L\) is sufficiently large (depending on \(v\) and these fixed parameters), full-torus spatial averages of translates of any bounded equal-time test supported in a fixed cube obey exponential concentration with tail probability at most \(2\exp(-c L^3)\), and both spatial averages of bounded multi-time observables and averages of bounded observables depending on the complete finite sequence of occupation changes in a fixed spatial window (with no prescribed bound on their number) concentrate faster than that inverse power of \(L^3\), uniformly on the compact interval.
  \item \emph{Uniform particle occupancy across disjoint cubes.} There exist constants \(\alpha, c > 0\) and an integer \(r_0 \ge 1\) depending only on \([a, b]\) such that for sufficiently large \(v\) and \(L\), uniformly over \(g \in [a, b]\) and any pairwise disjoint family \(\mathcal{F}\) of lattice cubes \(D\) of side \(m \in [r_0, L]\), the probability that every \(D \in \mathcal{F}\) contains at most \(\alpha\abs{D}\) particles at some imaginary time along the path is at most \(v^{\abs{\mathcal{F}}}\exp(-c\sum_{D \in \mathcal{F}} \abs{D})\).
  \item \emph{Mass carried by long cycles and sampled cycle-arc displacements.} Given \(m\) independent uniform particle labels sampled with replacement (coalescing repeated marks into a random set \(E \subset \{1,\dots,L^3\}\)), let \(A_E := \sum_{\ell \in E} \Delta_{\mathrm{arc},\ell,i}^2\) be the sum of squared lifted displacements along the half-open cycle arcs between successive marks, \(M_E := \sum_{\cC \cap E = \varnothing} \Delta_{\cC,i}^2\) the sum of squared displacements of cycles containing no sampled particle, and \(T_E := (\sum_{\cC \cap E \ne \varnothing} \Delta_{\cC,i})^2\) the squared total displacement of marked cycles, writing \(\E_{\mathrm{mark}}[\,\cdot\,]\) for the average over the \(m\) marks. For any \(\varepsilon > 0\) and sufficiently large fixed \(v\), \(\Prob(\abs{M_L/L^3 - 1} \ge \varepsilon)\) decays faster than every inverse power of \(L^3\) uniformly on \([a, b]\), and for every \(j \in \Nat\) and sufficiently large \(L\) there exists a threshold \(q \ge 1\) with \(q^{j+1} \le L\) such that for every sample size \(q \le m \le L\), every \(g \in [a, b]\), and every axis \(i\), \(\E[\E_{\mathrm{mark}}[A_E + 2 M_E]] \ge v^{1-\varepsilon} L^3\).
  \item \emph{Reconstructing \(Y_L + K_L\) and \(K_L\) from randomly marked particles.} For sufficiently large \(v\) and any \(j \in \Nat\), for all sufficiently large \(L\) there exists a sample size \(m > j\) with \(m^{j+1} \le L\) such that uniformly over \(g \in [a, b]\), all axes \(i\), and all \(t, \beta > 0\) with \(\beta t = v\), one has \(Y_L + K_L \le t\sqrt{m}\) together with the simultaneous normalized reconstructions
  \[
    \Bigl\lvert (Y_L + K_L) - \frac{\E[\E_{\mathrm{mark}}[A_E + 2 M_E + T_E]]}{\beta L^3}\Bigr\rvert \le t L^{-1/242},
    \qquad
    \Bigl\lvert K_L - \frac{\E[\E_{\mathrm{mark}}[A_E]]}{\beta L^3}\Bigr\rvert \le \frac{t}{(\lfloor \log_2 L\rfloor + 1)^j}.
  \]
  Separately, for every \(j \in \Nat\) and sufficiently large \(L\) there exists \(m_{\mathrm{cut}} > j\) with \(m_{\mathrm{cut}}^{2(j+1)} \le L\) such that for all \(s \ge m_{\mathrm{cut}}^2\), \(g \in [a, b]\), and axes \(i\),
  \[
    \E\!\biggl[\sum_{\abs{\cC} \le L^3/(2s)} \Delta_{\cC,i}^2\biggr] \le \frac{\beta t L^3}{\sqrt{m_{\mathrm{cut}}}}.
  \]
\end{enumerate}
\end{proposition}

Building on Proposition~\ref{prop:histories}, separate comparison estimates for the sum of individual squared windings and for the counterflow coefficient (removing the total-winding contribution via conditional comparison bounds) establish the uniform lower bounds \(Y_L + K_L \ge t v^{-\varepsilon}\) and \(K_L \ge t v^{-\varepsilon}\) on every compact interval \([a, b]\), and an additional weak-coupling estimate extends these lower bounds uniformly down to the inverse-temperature threshold \(g = \tau/v\) for any prescribed \(\tau > 0\). Combining this lower bound with the small-order upper bound~\eqref{eq:boundary-ceiling} at any \(\varepsilon \in (0, 1/4800)\) immediately yields a finite-volume negative-drag interval \([p, q]\) inside the positive-stiffness region (initially with \(D_L < -(7/16) t v^{-\varepsilon}\)). The simultaneous positive lower bounds \(Y_L \ge t c > 0\) and \(K_L \ge t v^{-\varepsilon}\) extend across \([w, q]\) and further down to \([\tau/v, q]\), while on the subinterval \([p, q]\) the drag obeys the sharper bound \(D_L < -(15/32) t v^{-\varepsilon}\). Passing from finite-volume bounds to continuous thermodynamic limits across the entire ordered interval \([\tau/v, r)\) and identifying the open two-dimensional negative-drag region \(U\) yields the next theorem.

\begin{theorem}[Ordinary thermodynamic limits and open negative-drag region]\label{thm:edge}
Fix \(\tau > 0\) and \(\varepsilon \in (0, 1/4800)\), and set \(d := 1536\,\ee^{131}\).
\begin{enumerate}
  \item \emph{Uniform boundedness and continuous counterflow limit.} For every \(b > 0\) and sufficiently large \(v\), there exists \(C > 0\) such that for all sufficiently large \(L\), \(t v^{-\varepsilon} \le K_L \le Y_L + K_L \le t C\) uniformly on \([\tau/v, b]\); furthermore, there exists a continuous function \(\kappa_v : [\tau/v, b] \to [v^{-\varepsilon}, \infty)\) such that \(K_L(t,\beta,\cdot,i) \to t\,\kappa_v\) uniformly on \([\tau/v, b]\) for every axis \(i\) and all \(t, \beta > 0\) with \(\beta t = v\).
  \item \emph{Jointly continuous order, ordinary limits on \([\tau/v, r)\), and open negative region.} There exist functions \(m, y, \kappa : (0,\infty)^2 \to \R\) and an open set \(U \subset (0,\infty)^2\) such that \((v, g) \mapsto m(v, g) \ge 0\) is jointly continuous on \((0,\infty)^2\) (recovering the iterated one-body correlation limit \(m(v,g)^2\)), and for all sufficiently large \(v\) (\(v \ge 1\), \(\tau/v < 2^{-26}\)) there exist \(2^{-26} < p < r \le d\) such that:
  \begin{enumerate}
    \item \(m(v, r) = 0\), \(m(v, g) > 0\) on \((0, r)\), and \((v, g) \in U\) for at least one \(g\);
    \item \(y(v,\cdot)\) is continuous and strictly positive on \([\tau/v, r)\), while \(\kappa(v,\cdot)\) is continuous with \(\kappa(v,\cdot) \ge v^{-\varepsilon}\) on \([\tau/v, d+2]\);
    \item every \(g\) with either \(g \in [p, r)\) or \((v, g) \in U\) satisfies \(g \in (2^{-26}, r)\) and
    \[
      \frac{y(v, g) - \kappa(v, g)}{2} \le -\frac{15}{32}\,v^{-\varepsilon};
    \]
    \item along every axis \(i\) and for all \(t, \beta > 0\) with \(\beta t = v\), \(K_L \to t\,\kappa(v,\cdot)\) uniformly on \([\tau/v, d+2]\); \(Y_L \to t\,y(v,\cdot)\) and \(D_L \to t(y(v,\cdot)-\kappa(v,\cdot))/2\) uniformly on every compact subinterval \([\tau/v, q] \subset [\tau/v, r)\) and pointwise on \([\tau/v, r)\); and \(Y_L \to 0\), \(D_L \to -t\,\kappa(v,\cdot)/2\) on \([d, d+2]\).
  \end{enumerate}
\end{enumerate}
\end{theorem}

The identification of the ordinary limit \(Y_L \to t\,y(v,g)\) on \([\tau/v, r)\) uses a folding and orientation-averaging construction that reduces the finite-volume total-winding second moment to a quadratic energy minimization problem on a graph; local correlation limits from Theorem~\ref{thm:neutral} determine bounded local observables of that graph, and comparing the minimizing potentials forces Cauchy convergence of \(Y_L\) along all integer side lengths. In parallel, the marked-arc reconstruction of Proposition~\ref{prop:histories}(4) uses the cycle-arc decomposition of labeled particle trajectories to identify the ordinary limit \(K_L \to t\,\kappa(v,g)\) uniformly on \([\tau/v, d+2]\), and cubic symmetry forces both limits to agree across all three axes. Joint continuity of the order parameter \(m(v, g)\) preserves both positive order on a compact intervening interval and a strict small-order stiffness upper bound \(C(v^{-1/4800} + m(v,g)^{1/2400}) < v^{-\varepsilon}/32\) in a two-dimensional neighborhood of the chosen point; combining this local upper bound with the counterflow lower bound opens the nonempty two-dimensional negative-drag region \(U \subset (0,\infty)^2\).

\subsection{Weak-coupling positive drag and the fixed-repulsion crossing}\label{subsec:rev-weak}

With the negative-drag superfluid band \([p, r)\) and the continuous thermodynamic limits of \(Y_L, K_L, D_L\) on \([\tau/v, r)\) in hand, completing Theorem~\ref{thm:reversal} reduces to proving \(D(w) > 0\) at a \emph{fixed} weak coupling \(w \in (0, \eta)\) chosen before the temperature sequence \(v_n \to \infty\). We first record the exact weak-coupling asymptotics in the perturbative regime where \(g\) vanishes alongside \(L \to \infty\), which explain both the origin of positive exchange drag and why a separate fixed-\(g\) argument is required.

\begin{theorem}[Perturbative \(O(g^2)\) drag and joint weak-coupling limits]\label{thm:weak-joint}
The weak-coupling perturbative regime satisfies the following quantitative bounds.
\begin{enumerate}
  \item \emph{Screened nonzero-frequency comparison integral.} For every \(R \ge 32\), \(\rho \in [1/2, 2]\), \(\tau \in (0, 1]\), and axis \(i\), let \(x(k) := \sum_{a=1}^3 2 R^2(1 - \cos k_a)\) and define
  \[
  \begin{gathered}
    P_m(k, u; h) := \frac{2\rho\,x(k)}{x(k)^2 + (2\pi(m+1) - h u)^2}, \\
    F_m(k) := \Bigl[\bigl(\tau^{-1} + P_m(k,0;0)\bigr)^{-1}\,\partial_h P_m(k, 2R\sin k_i; 0)\Bigr]^2.
  \end{gathered}
  \]
  Then \(\sum_{m=0}^\infty F_m(k)\) converges pointwise to a continuous function on \([-\pi,\pi]^3\) satisfying
  \[
    \frac{1}{(2\pi)^3}\int_{[-\pi,\pi]^3} \sum_{m=0}^\infty F_m(k)\,\dd k \ge \frac{\tau^2}{10^{14} R^3}.
  \]
  \item \emph{Uniform quadratic coefficient as \(g \downarrow 0\) and thermodynamic limit.} There exists a universal constant \(c > 0\) such that for sufficiently large \(v\), in every box \(L \ge 2\sqrt{v}\) and along every axis \(i\) (with \(\beta t = v\)), \(\lim_{g \downarrow 0} D_L(t,\beta,g,i)/g^2 = t A_v(L)\) with \(A_v(L) \ge c\sqrt{v}\), and \(A_v(L)\) converges as \(L \to \infty\) to a bulk limit \(a_v \ge c\sqrt{v}\).
  \item \emph{Fixed-temperature finite-volume crossover and joint weak-coupling windows.} Fix any \(\varepsilon \in (0, 1/4800)\). For sufficiently large fixed \(v\), there exists a fixed negative-drag band \([p, q]\) (independent of \(L\)) inside the positive-stiffness region such that for all sufficiently large \(L\) there exist \(L\)-dependent points \(0 < a_L < z_L < b_L < p\) across which \(D_L\) is strictly positive on \([a_L, z_L)\), vanishes at \(z_L\), is strictly negative on \((z_L, b_L]\) and on \([p, q]\) (with \(D_L < -(7/16) t v^{-\varepsilon}\) on \([p, q]\)), and remains nonpositive throughout \([z_L, q]\). Explicitly, \(Y_L, K_L \ge t\) whenever \(g v L^3 \le c\), and \(D_L \ge c t \sqrt{v}\,g^2\) whenever \(L \ge 2\sqrt{v}\) and \(g (v L^3)^3 \le c\sqrt{v}\). Consequently, along every positive sequence \(g_L = o(L^{-9})\) one has \(D_L(t,\beta,g_L,i)/g_L^2 \to t a_v\), while along every positive sequence \(g_L = o(L^{-3})\) both \(Y_L\) and \(K_L\) converge to a common bulk value \(t s_v\) satisfying \(0 \le 2 - s_v \le 2496\,v^{-3/2}\).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:weak-joint}(3) illustrates why perturbative windows alone do not settle the fixed-coupling limit: along \(g_L = o(L^{-3})\), \(Y_L\) and \(K_L\) share the same bulk limit \(t s_v\), and the explicit sufficient condition \(g \le c v^{-5/2} L^{-9}\) shrinks to zero as \(L \to \infty\). To keep \(w > 0\) \emph{fixed} while taking \(L \to \infty\), we separate the deficits \(2 - Y(w)/t\) and \(2 - K(w)/t\) directly at small fixed couplings. First, Theorem~\ref{thm:weak-counterflow} records a sufficient condition for positive drag at fixed coupling \(g = u^8\).

\begin{theorem}[Fixed weak-coupling counterflow deficit and sufficient condition for positive drag]\label{thm:weak-counterflow}
Fix \(\tau > 0\) and \(\varepsilon \in (0, 1/4800)\). There exist an unbounded sequence \(v_n \to \infty\) and constants \(\delta, b > 0\) such that for every \(u \in (0, \delta]\) and all sufficiently large \(n\), setting \(v = v_n\), one has \(v \ge 1\), \(\tau/v \le u^8\), and there exist \(p > \max(u^8, 2^{-26})\), \(q > p\), and continuous positive limits \(y, \kappa\) on \([\tau/v, q]\) (to which \(Y_L/t, K_L/t\) converge uniformly along every axis) satisfying \((y - \kappa)/2 \le -(15/32) v^{-\varepsilon}\) on \([p, q]\) and
\begin{equation}\label{eq:weak-deficit}
  \kappa(u^8) \le 2 - \frac{3}{4}\,b\,u^{15}.
\end{equation}
Moreover, whenever infinitely many side lengths \(L \ge 3\) obey the complementary upper bound on the stiffness deficit,
\begin{equation}\label{eq:weak-trial}
  2 - Y_L(1, v, u^8, 1) \le \frac{1}{2}\,b\,u^{15},
\end{equation}
it follows immediately that
\[
  \frac{y(u^8) - \kappa(u^8)}{2} \ge \frac{1}{8}\,b\,u^{15} > 0
\]
and there exists an interior zero \(z \in (u^8, p)\) with \(y(z) = \kappa(z) > 0\).
\end{theorem}

To establish Theorem~\ref{thm:reversal} without assuming~\eqref{eq:weak-trial}, we choose fixed weak couplings of the form \(w = Q^{-1920}\) with \(Q \in \Nat\) sufficiently large and divisible by four (so \(w \in (0, \eta)\)), and work at the positive deficit scale \(\rho \asymp Q^{-3096}\) (larger than the \(u^{15} = Q^{-3600}\) scale of Theorem~\ref{thm:weak-counterflow}). A strengthened tagged-particle current-spectrum and spectral-weight loss estimate gives the uniform counterflow deficit \(2 - \kappa(v_n, w) \ge \tfrac{3}{4}\rho\) along the unbounded sequence \(v_n \to \infty\). On the complementary side, a conserved trial-current construction on a periodic coarse mesh of cell width proportional to \(Q^{960}\) yields \(2 - Y_L(1, v_n, w, 1) \le \tfrac{1}{2}\rho\) along a sequence of compatible torus sizes tending to infinity. Because Theorem~\ref{thm:edge} has \emph{already} established that \(Y_L(1, v_n, w, 1) \to y(v_n, w)\) along \emph{all} integer side lengths \(L \to \infty\), the bound along this subsequence transfers directly to the ordinary thermodynamic limit, yielding \((y(v_n, w) - \kappa(v_n, w))/2 \ge c := \rho/8 > 0\) with \(c\) completely independent of \(n\). Applying the intermediate value theorem to the continuous function \(g \mapsto y(v_n, g) - \kappa(v_n, g)\) on \([w, p]\) produces the interior zero \(z \in (w, p)\) and completes the proof of Theorem~\ref{thm:reversal}.

\section{Macroscopic Cycles and Cycle-Resolved Winding Covariances}\label{sec:covariances}

We now turn to the second pillar of the paper: the universal \(\theta\,\PD(1)\) law for ranked macroscopic cycle lengths and the local asymptotic count and winding covariance matrix at every prescribed tuple of macroscopic \emph{integer} lengths, culminating in the joint results along a fixed-temperature sweep.

For any permutation \(\sigma \in S_N\) and cutoff \(d \in \Nat\), let \(\ell_1^{(d)}(\sigma) \ge \ell_2^{(d)}(\sigma) \ge \cdots\) denote the lengths of cycles of \(\sigma\) strictly exceeding \(d\), arranged in nonincreasing order with all subsequent entries set to zero, and set
\[
  r_{d,m}(\sigma) := \frac{\ell_m^{(d)}(\sigma)}{N} \qquad (m \ge 1),
  \qquad
  \mathbf{r}_d(\sigma) := \bigl(r_{d,1}(\sigma), r_{d,2}(\sigma), \dots\bigr) \in \ell^1.
\]
Call a functional \(F : [0,1]^\Nat \to \R\) \emph{bounded by \(1\) and \(1\)-Lipschitz in \(\ell^1\)} if \(\abs{F(x)} \le 1\) for all \(x\) and \(\abs{F(x) - F(y)} \le \norm{x - y}_{\ell^1} = \sum_{m=1}^\infty \abs{x_m - y_m}\) whenever the \(\ell^1\) distance is finite. Write \(\E_{\pi \sim \mathrm{Unif}(S_m)}\) for expectation over a uniformly random permutation \(\pi \in S_m\).

\begin{theorem}[Universal \(\theta\,\PD(1)\) law and uniform cycle-resolved winding covariances]\label{thm:cov}
Fix any compact positive coupling interval \([a, b] \subset (0,\infty)\). For every sufficiently large fixed \(v > 0\), there exist continuous functions \(\theta : [a, b] \to [19/20, 1)\) and \(\kappa_0 : [a, b] \to (0,\infty)\) such that for all \(t, \beta > 0\) with \(\beta t = v\), setting \(K(g) := t\,\kappa_0(g)\):
\begin{enumerate}
  \item \emph{Super-polynomial concentration of long-cycle mass.} For every \(\delta > 0\) and every integer \(q \ge 0\), once \(L\) is sufficiently large,
  \begin{equation}\label{eq:cov-conc}
    \sup_{g \in [a, b]} L^q\,\Prob_{L,t,\beta,g}\!\biggl(\Bigl\lvert \frac{M_L}{L^3} - \theta(g)\Bigr\rvert \ge \delta\biggr) \le 1.
  \end{equation}
  \item \emph{Ranked \(\theta\,\PD(1)\) limit in \(\ell^1\) bounded Lipschitz distance.} For every \(\varepsilon > 0\), there exists \(K_0 \in \Nat\) such that for all integers \(L, m \ge K_0\), all \(g \in [a, b]\), and every functional \(F\) bounded by \(1\) and \(1\)-Lipschitz in \(\ell^1\),
  \begin{equation}\label{eq:cov-ranked}
    \Bigl\lvert \E_{L,t,\beta,g}\bigl[F(\mathbf{r}_{L^2}(\sigma))\bigr]
      - \E_{\pi \sim \mathrm{Unif}(S_m)}\bigl[F(\theta(g)\,\mathbf{r}_0(\pi))\bigr] \Bigr\rvert \le \varepsilon.
  \end{equation}
  \item \emph{Uniform counterflow convergence.} Along every axis \(i \in \{1,2,3\}\), \(K_L(t,\beta,\cdot,i) \to K\) uniformly on \([a, b]\).
  \item \emph{Uniform counts and winding covariances at prescribed cycle lengths.} For every \(k \in \Nat\), every axis \(i \in \{1,2,3\}\), and \emph{both} deterministic scales \(s_L \in \{s_L^{\mathrm{nom}}, s_L^{\mathrm{mean}}\} = \{\theta(g) L^3,\, L^2 + \E[M_L]\}\), for every \(\delta > 0\) and \(\varepsilon > 0\), once \(L\) is sufficiently large, every \(g \in [a, b]\), every integer tuple \(\bj \in \Nat^k\) with \(\bp = \bj / s_L(g) \in \Delta_k(\delta)\), and all indices \(a, d \in \{1,\dots,k\}\) satisfy
  \begin{equation}\label{eq:cov-finite}
  \begin{gathered}
    \Bigl\lvert (\E A_{\bj})\prod_{m=1}^k j_m - 1 \Bigr\rvert \le \varepsilon, \\
    \Bigl\lvert B_{ad}(L,t,\beta,g,\bj,i) - \bigl(K(g)\,\delta_{ad}\,p_a + (Y_L(t,\beta,g,i) - K(g))\,p_a p_d\bigr)\Bigr\rvert \le \varepsilon.
  \end{gathered}
  \end{equation}
  \item \emph{Ordinary and subsequential stiffness limits.} Whenever \(g \in [a, b]\) and \(Y_L(t,\beta,g,i) \to y\) along all integers \(L \to \infty\),~\eqref{eq:cov-finite} holds at \(g\) with \(Y_L\) replaced by \(y\). More generally, at \emph{any} \(g \in [a, b]\) and along \emph{any} diverging subsequence \(L_n \to \infty\) satisfying \(Y_{L_n}(t,\beta,g,i) \to y\), for every \(\delta, \varepsilon > 0\) and all sufficiently large \(n\), every tuple \(\bj\) with \(\bp = \bj/s_{L_n}(g) \in \Delta_k(\delta)\) obeys \(\E[A_{\bj}] > 0\), \(\abs{(\E A_{\bj})\prod_m j_m - 1} \le \varepsilon\), and
  \begin{equation}\label{eq:cov-limit}
    \bigl\lvert B_{ad}(L_n,t,\beta,g,\bj,i) - \bigl(K(g)\,\delta_{ad}\,p_a + (y - K(g))\,p_a p_d\bigr)\bigr\rvert \le \varepsilon.
  \end{equation}
\end{enumerate}
\end{theorem}

Unifying Theorem~\ref{thm:reversal} with Theorem~\ref{thm:cov} on the single compact interval \([w, h + 1]\) (with \(h := 1536\,\ee^{131} + 1\)) yields our joint results along a single fixed-temperature sweep.

\begin{theorem}[Joint exchange-drag reversal and cycle-resolved covariances along a sweep]\label{thm:sweep}
Fix any hopping \(t > 0\) and any tolerance \(\eta > 0\). Then there exist a fixed weak coupling \(w \in (0, \eta)\), an unbounded sequence \(v_n \to \infty\), and an open set \(U \subset (0,\infty)^2\) such that:
\begin{enumerate}
  \item For every \((v, g) \in U\), there exist constants \(0 < Y_0 < K_0\) such that for every \(\beta > 0\) with \(\beta t = v\) and every axis \(i \in \{1,2,3\}\), \(Y_L(t,\beta,g,i) \to Y_0\) and \(K_L(t,\beta,g,i) \to K_0\) as \(L \to \infty\).
  \item For every sufficiently large \(n\), setting \(\beta := v_n / t > 0\), there exist couplings \(w < z < p < r < h\) with \((v_n, g) \in U\) for some \(g \in (w, r)\), together with functions \(m, \theta, Y, K : (0,\infty) \to \R\), such that:
  \begin{enumerate}
    \item \(m(g)^2 = \lim_{\abs{x}\to\infty}\lim_{L\to\infty} G_L(v_n, g; 0, x \bmod L)\) with \(m(g) > 0\) for all \(g \in (0, r)\) and \(m(r) = 0\);
    \item all conclusions (1)--(5) of Theorem~\ref{thm:cov} hold simultaneously on the entire compact interval \([w, h + 1]\) with functions \(\theta \in [19/20, 1)\) and \(K > 0\);
    \item \(Y\) is continuous and strictly positive on \([w, r)\) and vanishes on \([h, h + 1]\), with
    \[
      K(w) < Y(w), \qquad Y(z) = K(z) > 0, \qquad 0 < Y(g) < K(g) \quad (g \in [p, r));
    \]
    \item for every \(g \in [w, r) \cup [h, h + 1]\) and every axis \(i \in \{1,2,3\}\), one has the ordinary limits \(Y_L(t,\beta,g,i) \to Y(g)\) and \(D_L(t,\beta,g,i) \to (Y(g) - K(g))/2\), and for every \(k \in \Nat\) the uniform integer-length count and winding-covariance law~\eqref{eq:cov-limit} holds at \(g\) with \(y = Y(g)\) for \emph{both} deterministic scales \(s_L = \theta(g) L^3\) and \(s_L = L^2 + \E[M_L]\).
  \end{enumerate}
\end{enumerate}
\end{theorem}

Figure~\ref{fig:covariance} illustrates the exact structure of the limiting covariance matrix~\eqref{eq:cov-limit} across the four regimes of Theorem~\ref{thm:sweep}, together with the compact subsets \(\Delta_2(\delta)\) approaching the boundary of the open \(2\)-simplex \(\Delta_2\) on which uniform convergence holds.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (8.95,5.65);

  \draw[midgray,line width=0.55pt] (1.15,1.780) -- (8.95,1.780);
  \draw[midgray,densely dotted,line width=0.55pt] (5.05,0.95) -- (5.05,2.10);

  \draw[posblue,line width=1.3pt,smooth,domain=0:1,samples=40]
    plot ({1.15 + 7.80*\x}, {1.780 + 2.7647*(\x + 0.30*\x*\x)});
  \draw[inkdark,densely dashed,line width=1.1pt]
    (1.15,1.780) -- (8.95,4.545);
  \draw[negamber,line width=1.3pt,smooth,domain=0:1,samples=40]
    plot ({1.15 + 7.80*\x}, {1.780 + 2.7647*(\x - 0.65*\x*\x)});
  \draw[normred,dash dot,line width=1.2pt,smooth,domain=0:1,samples=40]
    plot ({1.15 + 7.80*\x}, {1.780 + 2.7647*(\x - \x*\x)});

  \draw[posblue,densely dotted,line width=1.15pt,smooth,domain=0:0.5,samples=25]
    plot ({1.15 + 7.80*\x}, {1.780 + 2.7647*(0.30*\x*\x)});
  \fill[posblue] ({1.15 + 7.80*0.45}, {1.780 + 2.7647*(0.30*0.45*0.45)}) circle (1.5pt);
  \draw[negamber,densely dotted,line width=1.15pt,smooth,domain=0:0.5,samples=25]
    plot ({1.15 + 7.80*\x}, {1.780 + 2.7647*(-0.65*\x*\x)});
  \fill[negamber] ({1.15 + 7.80*0.45}, {1.780 + 2.7647*(-0.65*0.45*0.45)}) circle (1.5pt);
  \draw[normred,densely dotted,line width=1.15pt,smooth,domain=0:0.5,samples=25]
    plot ({1.15 + 7.80*\x}, {1.780 + 2.7647*(-\x*\x)});
  \fill[normred] ({1.15 + 7.80*0.45}, {1.780 + 2.7647*(-0.45*0.45)}) circle (1.5pt);

  \node[anchor=north west,font=\scriptsize\bfseries,inner sep=0pt] at (1.26,5.55) {(a)};
  \draw[posblue,line width=1.3pt] (1.32,5.08) -- (1.76,5.08);
  \node[anchor=west,font=\fontsize{5.8pt}{6.6pt}\selectfont,inner sep=0pt]
    at (1.84,5.08) {\(Y/K = 1.30\;\; (D > 0)\)};
  \draw[inkdark,densely dashed,line width=1.1pt] (1.32,4.74) -- (1.76,4.74);
  \node[anchor=west,font=\fontsize{5.8pt}{6.6pt}\selectfont,inner sep=0pt]
    at (1.84,4.74) {\(Y/K = 1.00\;\; (D = 0)\)};
  \draw[negamber,line width=1.3pt] (1.32,4.40) -- (1.76,4.40);
  \node[anchor=west,font=\fontsize{5.8pt}{6.6pt}\selectfont,inner sep=0pt]
    at (1.84,4.40) {\(Y/K = 0.35\;\; (D < 0,\, Y > 0)\)};
  \draw[normred,dash dot,line width=1.2pt] (1.32,4.06) -- (1.76,4.06);
  \node[anchor=west,font=\fontsize{5.8pt}{6.6pt}\selectfont,inner sep=0pt]
    at (1.84,4.06) {\(Y/K = 0.00\;\; (\text{normal})\)};

  \node[anchor=east,font=\fontsize{5.8pt}{6.5pt}\selectfont,text=inkdark]
    at (8.82,5.32) {Diagonal \(B_{aa}/K\)};
  \node[anchor=west,font=\fontsize{5.8pt}{6.5pt}\selectfont,text=inkdark]
    at (5.20,1.25) {Off-diagonal \(B_{12}/K\) (\(p_1{=}p_2{=}p\))};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (8.95,5.65);
\foreach \tx in {1.15, 2.71, 4.27, 5.83, 7.39, 8.95} {
  \draw[black,line width=0.55pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.55pt] (\tx,5.65) -- (\tx,5.53);
}
\foreach \ty in {1.089, 1.780, 3.162, 4.545} {
  \draw[black,line width=0.55pt] (1.15,\ty) -- (1.27,\ty);
  \draw[black,line width=0.55pt] (8.95,\ty) -- (8.83,\ty);
}
\draw[black,line width=0.4pt] (1.15,2.471) -- (1.23,2.471);
\draw[black,line width=0.4pt] (8.95,2.471) -- (8.87,2.471);
\draw[black,line width=0.4pt] (1.15,3.854) -- (1.23,3.854);
\draw[black,line width=0.4pt] (8.95,3.854) -- (8.87,3.854);

\node[below=2pt,font=\scriptsize] at (1.15,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize] at (2.71,0.95) {\(0.2\)};
\node[below=2pt,font=\scriptsize] at (4.27,0.95) {\(0.4\)};
\node[below=2pt,font=\scriptsize] at (5.83,0.95) {\(0.6\)};
\node[below=2pt,font=\scriptsize] at (7.39,0.95) {\(0.8\)};
\node[below=2pt,font=\scriptsize] at (8.95,0.95) {\(1.0\)};
\node[font=\footnotesize] at (5.05,0.12) {Normalized cycle length \(p = j/s_L\)};

\node[left=2pt,font=\scriptsize] at (1.15,1.089) {\(-0.25\)};
\node[left=2pt,font=\scriptsize] at (1.15,1.780) {\(0\)};
\node[left=2pt,font=\scriptsize] at (1.15,3.162) {\(0.5\)};
\node[left=2pt,font=\scriptsize] at (1.15,4.545) {\(1.0\)};
\node[rotate=90,font=\footnotesize] at (0.20,3.30) {Scaled covariance \(B_{ad}/K\)};

\begin{scope}
  \clip (10.35,0.95) rectangle (15.05,5.65);

  \draw[inkdark,densely dashed,line width=0.8pt] (10.35,5.65) -- (15.05,0.95);

  \fill[posbluefill]
    ({10.35 + 4.70*0.12}, {0.95 + 4.70*0.12}) --
    ({10.35 + 4.70*0.76}, {0.95 + 4.70*0.12}) --
    ({10.35 + 4.70*0.12}, {0.95 + 4.70*0.76}) -- cycle;
  \draw[posblue,line width=1.0pt]
    ({10.35 + 4.70*0.12}, {0.95 + 4.70*0.12}) --
    ({10.35 + 4.70*0.76}, {0.95 + 4.70*0.12}) --
    ({10.35 + 4.70*0.12}, {0.95 + 4.70*0.76}) -- cycle;

  \draw[negamber,densely dotted,line width=1.0pt]
    ({10.35 + 4.70*0.12}, {0.95 + 4.70*0.12}) --
    ({10.35 + 4.70*0.44}, {0.95 + 4.70*0.44});
  \fill[posblue] ({10.35 + 4.70*0.44}, {0.95 + 4.70*0.21}) circle (1.9pt);
  \node[anchor=north,font=\fontsize{5.6pt}{6.3pt}\selectfont,text=posblue,inner sep=2pt]
    at ({10.35 + 4.70*0.45}, {0.95 + 4.70*0.20}) {\((p_1, p_2)\)};
  \fill[negamber] ({10.35 + 4.70*0.30}, {0.95 + 4.70*0.30}) circle (1.8pt);
  \node[anchor=south east,font=\fontsize{5.4pt}{6.1pt}\selectfont,text=negamber,inner sep=1.5pt]
    at ({10.35 + 4.70*0.29}, {0.95 + 4.70*0.31}) {\(p_1{=}p_2\)};

  \node[anchor=north east,font=\scriptsize\bfseries,inner sep=0pt] at (14.95,5.55) {(b)};
  \node[anchor=center,font=\fontsize{6.2pt}{7.0pt}\selectfont\bfseries,text=posblue]
    at ({10.35 + 4.70*0.24}, {0.95 + 4.70*0.50}) {\(\Delta_2(\delta)\)};
  \node[anchor=south,font=\fontsize{5.6pt}{6.3pt}\selectfont,text=inkdark,rotate=-45]
    at ({10.35 + 4.70*0.56}, {0.95 + 4.70*0.46}) {\(p_1 + p_2 = 1\)};
  \node[anchor=north east,font=\fontsize{5.5pt}{6.3pt}\selectfont,text=midgray,align=right]
    at (14.92,5.15) {Uniform\\[-0.5pt]count \& \(B_{ad}\)\\[-0.5pt]on \(\Delta_2(\delta)\)};
\end{scope}

\draw[black,line width=0.7pt] (10.35,0.95) rectangle (15.05,5.65);
\foreach \tx in {10.35, 12.70, 15.05} {
  \draw[black,line width=0.55pt] (\tx,0.95) -- (\tx,1.07);
  \draw[black,line width=0.55pt] (\tx,5.65) -- (\tx,5.53);
}
\foreach \ty in {0.95, 3.30, 5.65} {
  \draw[black,line width=0.55pt] (10.35,\ty) -- (10.47,\ty);
  \draw[black,line width=0.55pt] (15.05,\ty) -- (14.93,\ty);
}
\node[below=2pt,font=\scriptsize] at (10.35,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize] at (12.70,0.95) {\(0.5\)};
\node[below=2pt,font=\scriptsize] at (15.05,0.95) {\(1\)};
\node[font=\footnotesize] at (12.70,0.12) {Normalized share \(p_1 = j_1/s_L\)};

\node[left=2pt,font=\scriptsize] at (10.35,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize] at (10.35,3.30) {\(0.5\)};
\node[left=2pt,font=\scriptsize] at (10.35,5.65) {\(1\)};
\node[rotate=90,font=\footnotesize] at (9.58,3.30) {Normalized share \(p_2 = j_2/s_L\)};
\end{tikzpicture}
\caption{Limiting cycle-resolved winding covariance law~\eqref{eq:cov-limit} and range of uniform convergence. \textbf{(a)}~Exact limiting scaled diagonal variance \(B_{aa}/K = p + (Y/K - 1)p^2\) (upper curves) and off-diagonal covariance \(B_{12}/K = (Y/K - 1)p^2\) for equal lengths \(p_1 = p_2 = p \in (0, 1/2)\) (dotted lower curves) across the four regimes of Theorem~\ref{thm:sweep}: weak-coupling positive drag (illustrative ratio \(Y/K = 1.30\), blue), a proven zero of the drag (\(Y/K = 1\), dashed dark), strong-coupling superfluid negative drag (illustrative ratio \(Y/K = 0.35\), amber; on the interval \([p, r)\) established in Theorem~\ref{thm:reversal} the proof yields \(Y/K \le 1/16\)), and the strong-coupling normal interval (\(Y/K = 0\), dash-dotted red, giving the exact parabola \(p(1-p)\) and \(-p^2\)). \textbf{(b)}~Open \(2\)-simplex \(\Delta_2 = \{p_1, p_2 > 0,\, p_1 + p_2 < 1\}\) and compact subset \(\Delta_2(\delta)\) (shaded blue, shown for \(\delta = 0.12\)) on which both the count asymptotic \((\E A_{\bj})\prod_a j_a = 1 + o(1)\) and the covariance matrix \(B_{ad}\) converge uniformly, including along the tied-length diagonal \(p_1 = p_2\) (dotted amber) where falling factorials count ordered distinct cycles.}
\label{fig:covariance}
\end{figure}

\subsection{Long-cycle density and the ranked Poisson--Dirichlet law}\label{subsec:cov-pd}

The proof of Theorem~\ref{thm:cov} begins by controlling the short and mesoscopic cycle lengths uniformly across \([a, b]\) (and even down to \([\tau/v, b]\)) and establishing the partition law induced by randomly sampled particles, which implies \(\ell^1\) bounded Lipschitz convergence to \(\theta\,\PD(1)\).

\begin{proposition}[Cycle tightness and partition induced by randomly sampled particles]\label{prop:pd}
Fix \(0 < a \le b\) and \(\tau > 0\).
\begin{enumerate}
  \item \emph{Uniform short-cycle tightness and mesoscopic suppression.} For sufficiently large \(v\), there exists \(c > 0\) such that for all \(L \ge 3\), \(g \in [a, b]\), \(t, \beta > 0\) with \(\beta t = v\), and every integer \(m \ge 1\),
  \[
    m\,\E_{L,t,\beta,g}\!\Bigl[\#\{\ell \in \{1,\dots,L^3\} : m^{482} < \abs{\cC(\ell)} \le L^2\}\Bigr] \le c L^3.
  \]
  Furthermore, uniformly on the extended interval \([\tau/v, b]\), for any \(j \in \Nat\) and sufficiently large \(L\) there exists \(m > j\) with \(m^{j+1} \le L\) such that
  \[
    (\lfloor \log_2 L\rfloor + 1)^j\,\E_{L,t,\beta,g}\!\Bigl[\#\{\ell : m < \abs{\cC(\ell)} \le L^3 / m\}\Bigr] \le L^3.
  \]
  \item \emph{Continuous long-cycle density.} For sufficiently large \(v\), there exists a continuous function \(\theta : [\tau/v, b] \to [19/20, 1)\) obeying \(\theta(g) \le 1 - \ee^{-(1 + v(6+g))}\) such that \(M_L / L^3\) concentrates in probability around \(\theta(g)\) uniformly on \([\tau/v, b]\) (and super-polynomially on \([a, b]\)), \(s_L^{\mathrm{mean}}(g) / L^3 \to \theta(g)\) uniformly, and \(s_L^{\mathrm{mean}}(g) / (\theta(g) L^3) \to 1\) uniformly.
  \item \emph{Partition induced by randomly sampled particles.} For sufficiently large \(v\), every \(m \in \Nat\), every \(\varepsilon > 0\), and all sufficiently large \(L\), uniformly over \(g \in [a, b]\) and every functional \(F\) bounded by \(1\) on equivalence relations on \(\{1,\dots,m\}\),
  \[
    \Bigl\lvert \E_{L,t,\beta,g}\!\biggl[\frac{1}{L^{3m}}\sum_{y \in \{1,\dots,L^3\}^m} \ind{\forall r,\,\abs{\cC(y_r)} > L^2}\,F(\sim_{\sigma, y})\biggr]
      - \theta(g)^m\,\E_{\pi \sim \mathrm{Unif}(S_m)}\bigl[F(\sim_\pi)\bigr]\Bigr\rvert \le \varepsilon,
  \]
  where \(r \sim_{\sigma, y} s\) holds iff \(y_r\) and \(y_s\) belong to the same cycle of \(\sigma\).
\end{enumerate}
\end{proposition}

To pass from Proposition~\ref{prop:pd}(3) to the \(\ell^1\) bounded Lipschitz law~\eqref{eq:cov-ranked}, following each permutation cycle from one sampled particle to the next induces a permutation of the sampled labels; local exchanges allow us to compare this induced permutation with a uniform permutation, while short-cycle tightness bounds the vanishing discrepancy between the physical long-cycle indicator (\(\abs{\cC} > L^2\)) and the condition that a sampled particle can participate in local exchanges. Sampling \(m\) labels with replacement produces the factor \(\theta(g)^m\) from the probability that all \(m\) sampled particles land in long cycles. Bounding the mean-squared sampling error together with the expected number of sampled blocks, and using the fact that descending rearrangement is a contraction for the \(\ell^1\) norm, yields the uniform bound~\eqref{eq:cov-ranked} valid once both \(L\) and \(m\) exceed a single threshold \(K_0(\varepsilon)\).

\subsection{Deconvolving individual integer lengths}\label{subsec:cov-deconv}

Establishing~\eqref{eq:cov-finite} for \emph{exact prescribed integer tuples} \(\bj = (j_1, \dots, j_k)\) requires a much finer local limit analysis than~\eqref{eq:cov-ranked}, because particle sampling automatically convolves the tuple count \(A_{\bj}\) and the winding sum \(S_{\bj,i}^{(a,d)}\) with a smooth macroscopic sampling kernel over neighboring lengths. Our proof removes this smoothing kernel without imposing any a priori regularity hypothesis on the canonical expectations through four coupled mechanisms:

\begin{enumerate}
  \item \emph{Recovering the two stiffness coefficients from sampled cycle segments.} Sampling particle labels with replacement yields the normalized expectations \(\E[\E_{\mathrm{mark}}[A_E]]/(\beta L^3)\) (approximating \(K_L\)) and \(\E[\E_{\mathrm{mark}}[A_E + 2M_E + T_E]]/(\beta L^3)\) (approximating \(Y_L + K_L\), Proposition~\ref{prop:histories}(4)). Subtracting twice the first from the second extracts \(Y_L(g) - K_L(g)\) (and hence \(Y_L(g) - K(g)\) once \(K_L \to K\)), because the same positive sampling kernel acts simultaneously on the tuple counts \(A_{\bj}\) and on the quadratic winding weights \(S_{\bj,i}^{(a,d)}\).
  \item \emph{Smoothness under unit length shifts.} To control very small integer shifts \(\bj \mapsto \bj'\) (at high discrete Fourier frequencies), a separate concentration estimate supplies a positive density of singly occupied sites untouched by occupation jumps along the path history; inserting or detaching these stationary particles at local exchange sites shows that the expected number of selected cycle tuples and their winding sums vary smoothly under unit shifts uniformly on compact subsets of \(\Delta_k\).
  \item \emph{Intermediate-frequency phase cancellation.} To suppress intermediate Fourier frequencies between the macroscopic sampling scale and the unit-shift scale, we exploit the separation \(\sum_{a=1}^k p_a \le 1 - \delta\) from the simplex boundary: because the prescribed cycles occupy at most a fraction \(1 - \delta\) of the limiting long-cycle mass, a positive fraction of long-cycle mass remains outside those cycles and supplies auxiliary contact pairs connecting each selected cycle to the exterior at local sites where trajectories meet. On the selection event where the marked roots lie in distinct cycles, we evaluate the transport weight on the high-probability event that the selected cycles carry sufficiently many auxiliary contact pairs well separated along the cycle arcs (controlling the complementary exceptional event separately); applying local exchanges varies the cycle lengths and generates Fourier phase cancellation while both the induced length-shift phases and the additive shifts in the selected cycle windings are tracked explicitly; polarization of nonnegative quadratic forms then recovers the mixed winding moments \(B_{ad}\).
  \item \emph{Deconvolution and equivalence of normalizations.} Combining the unit-shift estimate and the intermediate-frequency phase cancellation yields a uniform local smoothness bound on both the normalized counts and the quadratic winding expectations. Deconvolving the positive sampling kernel then recovers~\eqref{eq:cov-finite} for the deterministic scale \(s_L^{\mathrm{nom}} = \theta(g) L^3\). Theorem~\ref{thm:lengths-scales}(2) transfers~\eqref{eq:cov-finite} identically to \(s_L^{\mathrm{mean}} = L^2 + \E[M_L]\), and identifying the common limiting density \(\theta\) across super-polynomial concentration, the ranked \(\theta\,\PD(1)\) limit, and~\eqref{eq:cov-finite} establishes Theorem~\ref{thm:cov}.
\end{enumerate}

Finally, Theorem~\ref{thm:sweep} follows by applying Theorem~\ref{thm:reversal} with \(\tau = 1\) and \(\varepsilon = 1/10000\) (which fixes \(w \in (0, \eta)\) and \(v_n \to \infty\)) and combining it with Theorem~\ref{thm:cov} on \([w, d + 2] = [w, h + 1]\) where \(h = d + 1\). Because \(K_L(t,\beta,\cdot,i)\) converges uniformly on \([w, d + 2]\) in both theorems, uniqueness of limits forces the counterflow coefficient \(K(g)\) in the integer-length covariance law~\eqref{eq:cov-finite} to coincide identically with the counterflow coefficient governing the sign reversal \(D(g) = (Y(g) - K(g))/2\). Since \(Y_L \to Y\) on \([w, r)\) and \(Y_L \to 0\) on \([h, h + 1]\), Theorem~\ref{thm:cov}(5) delivers~\eqref{eq:cov-limit} with \(y = Y(g)\) throughout \([w, r) \cup [h, h + 1]\).

\section{Physical Interpretation and Experimental Context}\label{sec:discussion}

\subsection{Single-species exchange drag versus two-component Andreev--Bashkin entrainment}\label{subsec:disc-ab}

In a two-component superfluid mixture~\cite{Andreev1975,Fil2005,Nespolo2017,Kaurov2005,Sellin2018}, the linear response to species-dependent Peierls twists \((\varphi_1, \varphi_2)\) is governed by a \(2 \times 2\) helicity matrix
\[
  \Upsilon_{\alpha\gamma}
  = \frac{\E[W^{(\alpha)} W^{(\gamma)}]}{\beta L}
  \qquad (\alpha, \gamma \in \{1, 2\}),
\]
whose off-diagonal entry \(\Upsilon_{12}\) measures nondissipative entrainment (Andreev--Bashkin drag) between species \(1\) and species \(2\). In the lattice two-component Bose--Hubbard model~\cite{Kuklov2003,Kuklov2004,Kaurov2005,Sellin2018}, strong interactions produce distinct paired phases: the paired superfluid with positive saturated drag and, at commensurate total filling when phase separation is avoided, the supercounterfluid with negative saturated drag (\(\Upsilon_{11} + \Upsilon_{22} + 2\Upsilon_{12} = 0\) and \(\Upsilon_{12} = -\Upsilon_{11} < 0\)). Numerical simulations have also mapped filling-driven sign changes of \(\Upsilon_{12}\) inside the two-component superfluid~\cite{Sellin2018}, and counterflow superfluidity in a two-component optical-lattice Mott insulator has been observed via quantum-gas microscopy and spin correlations~\cite{Zheng2025}.

Our theorems reveal a remarkable single-species equilibrium analogue of this structure inside the Feynman cycle ensemble of the \emph{one-component} Bose--Hubbard model. Under the average~\eqref{eq:model-B}, in which each admissible ordered \(k\)-tuple of distinct macroscopic permutation cycles of prescribed integer lengths \(j_a = p_a s_L\) is counted once, the \(k \times k\) winding covariance matrix~\eqref{eq:cov-limit} takes the form
\begin{equation}\label{eq:disc-matrix}
  B_{ad} = K\,\delta_{ad}\,p_a + 2 D\,p_a p_d + o(1),
  \qquad
  2 D = Y - K.
\end{equation}
Here distinct permutation cycles play a role analogous to that of fluid components whose statistical weights are their normalized lengths \(p_a \in (0, 1)\). The diagonal term \(K p_a\) represents the intrinsic diffusive winding mobility of a cycle of length \(p_a \theta L^3\) (growing linearly with cycle length, as expected for a random walk of duration proportional to \(p_a \theta L^3\)), whereas the rank-one term \(2 D p_a p_d = (Y - K) p_a p_d\) contributes to both diagonal and off-diagonal entries and encodes the collective inter-cycle coupling:
\begin{itemize}
  \item \emph{Weak repulsion (\(g = w\)): positive inter-cycle winding correlations (\(D > 0\), \(Y > K\)).}
  Why does turning on weak repulsion produce \emph{positive} rather than negative exchange drag? At \(g = 0\), distinct cycles are statistically independent conditional on their lengths and \(Y = K\). Weak repulsion creates a larger deficit in the single-particle counterflow mobility \(K\) than in the collective superfluid stiffness \(Y\) at the fixed weak coupling \(w\) (as established quantitatively in Section~\ref{subsec:rev-weak}). A possible microscopic interpretation is that two bosons moving in opposite directions incur a higher energetic cost from close encounters than two bosons moving collectively with a shared phase twist, tilting the length-conditioned covariance~\eqref{eq:disc-matrix} toward positive off-diagonal correlation \(B_{ad} = 2Dp_a p_d + o(1) > 0\) (\(a \ne d\)).
  \item \emph{Zero-drag crossover (\(g = z\)): vanishing cross-covariance (\(D = 0\), \(Y = K > 0\)).}
  At the interior zero \(z \in (w, p)\), the two competing mechanisms cancel exactly at the level of second moments: \(B_{ad} = K \delta_{ad} p_a + o(1)\), restoring diagonal cycle-winding covariance inside an interacting superfluid with \(Y(z) = K(z) > 0\) and \(m(z) > 0\).
  \item \emph{Near the disappearance of one-body order (\(g \in [p, r)\)): negative superfluid drag (\(D < 0\), \(0 < Y < K\)).}
  As repulsion approaches the disappearance of one-body order at \(r\), the small-order upper bound~\eqref{eq:boundary-ceiling} suppresses the global superfluid stiffness \(Y\) well below the counterflow lower bound \(K \ge t v_n^{-\varepsilon}\) (yielding \(Y/K \le 1/16\)) \emph{before} condensation and superfluidity disappear, reversing \(D = (Y - K)/2\) to strictly negative values inside the superfluid phase (and across an open two-dimensional region \(U\) in the \((\beta t, g)\) plane). Physically, stronger repulsion penalizes net current fluctuations more strongly than virtual exchange mobility, so distinct macroscopic cycles now carry negative length-conditioned cross-winding covariance \(B_{ad} = 2 D p_a p_d + o(1) < 0\) (\(a \ne d\)), partially cancelling each other's current while leaving a strictly positive net superfluid stiffness \(Y > 0\).
  \item \emph{Strong-coupling normal band (\(g \in [h, h+1]\)): total-winding cancellation (\(Y = 0\), \(D = -K/2 < 0\)).}
  In the strong-coupling normal band with active superexchange (well below the extreme-repulsion cutoff \(g \ge 2v/\log(9/7)\) where macroscopic cycles and \(K\) also vanish~\cite{MisakiFixedT}), the total winding stiffness vanishes (\(Y = 0\)) and~\eqref{eq:disc-matrix} reduces to \(B_{ad} = K p_a(\delta_{ad} - p_d) + o(1)\). The limiting diagonal entry becomes the inverted parabola \(K p_a(1 - p_a)\) and the off-diagonal entry becomes \(-K p_a p_d\), matching the coupled Brownian-bridge covariance proved for three-dimensional random interchange in~\cite{MisakiInterchange}. Note that for any pair \((p_a, p_d) \in \Delta_2\), the \(2 \times 2\) determinant \(\det B_{\{a,d\}} = K^2 p_a p_d(1 - p_a - p_d) + o(1)\) remains strictly positive, so saturation here reflects exact cancellation of the total winding across all cycles rather than perfect pairwise anticorrelation. Consistently with the macroscopic winding profile of~\cite{MisakiFixedT} (where \(I_L/L \to \kappa_{\mathrm{old}}\) without the factor \(\beta^{-1}\), so \(\kappa_{\mathrm{old}} = \beta K / 2\) when \(Y = 0\)), multiplying the limiting diagonal density \(K p(1 - p)\) by \(\beta\) and integrating against the \(\PD(1)\) cycle-intensity measure \(\dd p / p\) over \([\rho/\theta, 1]\) recovers \((\beta K/2)\max(1 - \rho/\theta, 0)^2 = \kappa_{\mathrm{old}}\max(1 - \rho/\theta, 0)^2\).
\end{itemize}

One important conceptual distinction separates single-species exchange drag from two-component Andreev--Bashkin drag. In a two-component system, species labels are conserved physical quantum numbers, so independent species twists \(\varphi_1, \varphi_2\) can be applied externally (for example via state-dependent optical potentials or synthetic gauge fields, while antiparallel counterflow correlations have been probed via spin-resolved quantum-gas microscopy~\cite{Zheng2025}). In a single-species Bose gas, identical bosons cannot be tagged by a static Hamiltonian twist without breaking permutation symmetry; thus \(D\) and \(B_{ad}\) are intrinsic equilibrium path-integral observables of the Feynman cycle decomposition rather than directly accessible linear-response coefficients to an external two-field probe.

\subsection{Numerical probes and open questions}\label{subsec:disc-outlook}

Although our proofs operate at asymptotically low temperatures to obtain rigorous bounds, the exchange-drag sign reversal itself is directly testable by modern continuous-time worldline and worm quantum Monte Carlo simulations~\cite{Prokofev1998,Capogrosso2007,Shpani2020} of the three-dimensional unit-filling Bose--Hubbard model~\eqref{eq:intro-H}. In worldline implementations that retain particle connectivity or sample how worldlines reconnect into permutation cycles, \(Y_L\), \(K_L\), and \(D_L = (Y_L - K_L)/2\) can be measured directly from closed configurations; measuring the exact-length covariance \(B_{ad}\) may additionally require enhanced sampling or dedicated estimators because prescribed macroscopic length tuples are rare (\(\E[A_{\bj}] \asymp L^{-3k}\)). Mapping the zero-drag locus \(D(\beta t, g) = 0\), where present, numerically across the superfluid dome up to the zero-temperature Mott tip \(U_c/t \approx 29.34\)~\cite{Capogrosso2007} would reveal how close the reversal lies to the Mott transition at experimentally relevant temperatures in three-dimensional optical lattices~\cite{Greiner2002,Carcy2021}.

Several mathematical questions remain open for future work:
\begin{enumerate}
  \item \emph{Uniqueness and monotonicity.} Is the zero-drag coupling \(z\) unique along a cold isotherm, and is \(D(g)\) monotone decreasing on \([w, r)\)? Likewise, is the ordered phase free of re-entrance beyond the first vanishing point \(r\)?
  \item \emph{Coincidence of condensation and superfluid thresholds.} Does the first vanishing point \(r\) of the one-body order parameter \(m(g)\) coincide with the first vanishing point of the superfluid stiffness \(Y(g)\), and does \(Y_L\) possess an ordinary limit throughout \([r, d)\)?
  \item \emph{Dimension and universality.} Does a two-dimensional analogue of exchange-drag reversal occur inside the Berezinskii--Kosterlitz--Thouless superfluid phase, where \(m = 0\) at all positive temperatures yet \(Y > 0\) persists below the BKT transition?
  \item \emph{Two-component mixtures.} Can the tagged-particle spectral bounds, conserved trial-current constructions, and local deconvolution methods developed here be adapted to prove an interaction-driven sign reversal of the genuine two-component Andreev--Bashkin drag \(\Upsilon_{12}\) inside the paired or miscible superfluid phase of the two-component Bose--Hubbard model?
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

Every theorem and proposition in Sections~\ref{sec:model}--\ref{sec:covariances} has been formally proved from first principles in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) inside the standalone Apache-2.0 Lake package \code{bh_drag}, distributed in the repository \code{bh-drag-lean} (\url{https://github.com/takkyu2/bh-drag-lean}, commit \code{77e20ed93d6377fa}; archived on Zenodo at \href{https://doi.org/10.5281/zenodo.25946081}{doi:10.5281/zenodo.25946081}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point arithmetic, external numerical solver, or external data table enters any proof.

\subsection{Theorem and module concordance}\label{subsec:app-concordance}

The independent specification file \code{Challenge.lean} (997 physical lines, 82,706 bytes, SHA-256 \code{60e83a06708018a4...}) imports only \code{Mathlib}, states all public definitions in the \code{Mott}, \code{Mott.Wind}, and \code{Drag} namespaces (indexing coordinate axes by \code{Fin 3}, i.e., \(\{0,1,2\}\) rather than \(\{1,2,3\}\)), and places one deliberate \code{:= by sorry} placeholder at each of the seventy-two comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (1,299 physical lines, 64,358 bytes) imports no part of \code{Challenge.lean}; its transitive import closure spans all 8,332 local solution modules with zero unreachable proof files and zero \code{sorry} placeholders.

Across the standalone repository (8,375 files totaling 27,534,923 bytes, or 26.26~MiB, excluding \code{.git} and \code{.lake}), there are 8,335 Lean \code{module} files totaling 670,347 physical lines (longest file: \code{BH/PairedPaths.lean} at 4,143 lines, well under the 10,000-line per-file limit). The repository reuses or adapts Apache-2.0 libraries from three published companion projects by the same author, all compiled and kernel-checked from source here: 20 modules under \code{BH/} from \code{cubic-bose-hubbard-bec-lean} (\href{https://doi.org/10.5281/zenodo.25576090}{doi:10.5281/zenodo.25576090}); 537 files comprising \code{BaseSolution.lean}, \code{Specification.lean}, 373 modules under \code{Mott/}, and 162 modules under \code{Winding/} (the local transitive closure of \code{Winding.Uniform}), together with the adapted file \code{Drag/VoltageRisk.lean}, from \code{mott-winding-lean} (\href{https://doi.org/10.5281/zenodo.25613873}{doi:10.5281/zenodo.25613873}); and 37 adapted modules under \code{Drag/Relay*} and \code{Drag/Ridge*} porting permutation, conditional-sampling, and box-grid utilities from \code{mott-cycles-3d-lean} (\href{https://doi.org/10.5281/zenodo.25577104}{doi:10.5281/zenodo.25577104}). The remaining 7,736 modules under \code{Drag/}, along with \code{Challenge.lean}, \code{Solution.lean}, \code{Axioms.lean}, and \code{scripts/Interface.lean}, are new to this repository.

Tables~\ref{tab:concordance-1}--\ref{tab:concordance-3} map all seventy-two registered comparison targets in \code{comparator.json} (all inside namespace \code{Drag}) to the theorems and propositions in Sections~\ref{sec:model}--\ref{sec:covariances}. Table~\ref{tab:proof-map} summarizes the implementing Lean subsystems for each proof stage.

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.03}
\setlength{\tabcolsep}{3.3pt}
\caption{Concordance Part~I: targets 1--25 in \code{comparator.json} (namespace \code{Drag}), covering the canonical model, finite-volume structure, and canonical one-body limits (Sections~\ref{sec:model} and~\ref{subsec:rev-order}).}
\label{tab:concordance-1}
\begin{tabularx}{\linewidth}{@{}rl>{\raggedright\arraybackslash}p{2.95cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Manuscript & Lean declaration & Scope and primary proof file \\
\midrule
1 & Thm.~\ref{thm:canonical} & \code{canonical} & Normalization, cycle lift \(\Delta = L W\), summability, \((Y_L-K_L)/2 = D_L\), \(F''(0) = L Y_L\) (\code{Solution.lean}) \\
2 & Thm.~\ref{thm:finite-sweep}(3) & \code{cold_stiffness} & Weak-coupling floor \(G \ge 33/50\) and \((161/100)t \le Y_L \le 2t\) (\code{Solution.lean}) \\
3 & Thm.~\ref{thm:finite-sweep}(1) & \code{repulsion} & Finite-box real analyticity and \(O(g^0), O(g^1)\) vanishing \(D_L = g^2 q(g)\) (\code{Solution.lean}) \\
4 & Thm.~\ref{thm:weak-joint}(1) & \code{screened} & Lower bound \(\tau^2/(10^{14} R^3)\) for screened nonzero-frequency integral (\code{Solution.lean}) \\
5 & Thm.~\ref{thm:finite-sweep}(2) & \code{finite_negative} & Fixed-box strong-repulsion negative drag \(0 < Y_L < K_L\) (\code{Solution.lean}) \\
6 & Thm.~\ref{thm:finite-sweep}(3) & \code{same_temperature} & Weak \(\liminf Y_L\) floor, deep decay \(Y_L \to 0\) (\(g \ge 1536\ee^{131}\)), intermediate levels (\code{Solution.lean}) \\
7 & Thm.~\ref{thm:lengths-scales}(1) & \code{ordered_lengths} & Valid-tuple positivity, zero first moments, analyticity, positive definiteness (\code{Solution.lean}) \\
8 & Thm.~\ref{thm:lengths-scales}(2) & \code{two_scales} & Equivalence of \(\theta L^3\) and \(L^2 + \E[M_L]\), passage to \code{Eq10}, simplex exhaustion (\code{Solution.lean}) \\
9 & Thm.~\ref{thm:finite-sweep}(1) & \code{finite_zeros} & Finiteness of \(\{g > 0 : Y_L = K_L\}\) in any fixed box (\code{Solution.lean}) \\
10 & Thm.~\ref{thm:finite-sweep}(2) & \code{finite_reversal} & Fixed-box low-temperature \(O(g^2)\) drag and analytic sign reversal (\code{Solution.lean}) \\
11 & Thm.~\ref{thm:finite-sweep}(3) & \code{normal_strip} & Volume-uniform normal strip \([a_0 v, b_0 v]\) with \(Y_L \to 0\) and \(D_L \le -d_1/\beta\) (\code{Solution.lean}) \\
12 & Prop.~\ref{prop:tails}(1) & \code{spatial_currents} & Exponential Laplace bounds for signed bond currents and unsigned activity (\code{Solution.lean}) \\
13 & Prop.~\ref{prop:tails}(2) & \code{total_tails} & Repulsion-uniform Laplace and factorial moment bounds for \(W_i\) (\code{Solution.lean}) \\
14 & Prop.~\ref{prop:tails}(6) & \code{finite_cycles} & Uniform singleton lower bound \(\ee^{-(1+v(6+g))}\) and \(\theta \le 1 - d_0 < 1\) (\code{Solution.lean}) \\
15 & Prop.~\ref{prop:tails}(3) & \code{simultaneous} & Box-independent exponential bound on simultaneous peaks and touching hops (\code{Solution.lean}) \\
16 & Prop.~\ref{prop:tails}(4) & \code{spatial_quadratic} & Sharp interacting inhomogeneous diamagnetic bound on \(\E[\Phi_f^2]\) (\code{Solution.lean}) \\
17 & Prop.~\ref{prop:tails}(5) & \code{local_correlation} & Short-range lower bound \(G_L(0, z) \ge 1 - \frac{3}{2}R^2(g/2 + 2v^{-1})\) (\code{Solution.lean}) \\
18 & Prop.~\ref{prop:midpoint}(1) & \code{chemical_potential} & Unique density-matched comparison chemical potential \(\mu \in [-v^{-1}, 6+g]\) (\code{Solution.lean}) \\
19 & Prop.~\ref{prop:midpoint}(2) & \code{midpoint_estimate} & Half-period quadratic comparison between equal-time and midpoint kernels (\code{Solution.lean}) \\
20 & Prop.~\ref{prop:midpoint}(3) & \code{midpoint_gradient} & Two-step \(\ell^2\) midpoint gradient bound for all integer sides \(L \ge 3\) (\code{Solution.lean}) \\
21 & Prop.~\ref{prop:midpoint}(3) & \code{midpoint_regular} & One-step \(\ell^4\) midpoint bound and equal-time-to-midpoint \(\ell^2\) row bound (\code{Solution.lean}) \\
22 & Prop.~\ref{prop:midpoint}(4) & \code{spatial_order} & Cluster-point spatial limit \(a \in [0,1]\), block error, low-\(T\) condensate floor (\code{Solution.lean}) \\
23 & Thm.~\ref{thm:neutral}(1) & \code{canonical_pressure} & Canonical pressure limit \(p\) and vanishing grand-to-canonical projection cost (\code{Solution.lean}) \\
24 & Thm.~\ref{thm:neutral}(1) & \code{local_agreement} & Supporting-slope canonical/grand agreement outside countable sets (\code{Solution.lean}) \\
25 & Thm.~\ref{thm:neutral}(2) & \code{neutral_limit} & Locally uniform one-body limits, continuous \(m(g)\), first zero \(r \in (2^{-26}, d]\) (\code{Solution.lean}) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.03}
\setlength{\tabcolsep}{3.3pt}
\caption{Concordance Part~II: targets 26--52 in \code{comparator.json} (namespace \code{Drag}), covering stiffness bounds, canonical histories, response reconstruction, and finite-volume drag intervals (Sections~\ref{subsec:rev-order}--\ref{subsec:rev-weak}).}
\label{tab:concordance-2}
\begin{tabularx}{\linewidth}{@{}rl>{\raggedright\arraybackslash}p{3.65cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Manuscript & Lean declaration & Scope and primary proof file \\
\midrule
26 & Thm.~\ref{thm:boundary}(1) & \code{ordered_current} & Uniform positive stiffness floor on compact sets with \(m > 0\) (\code{Solution.lean}) \\
27 & Thm.~\ref{thm:neutral}(3) & \code{canonical_blocks} & Strict canonical block-average decay \(O(r^{-4/3} + (vr)^{-1/2})\) (\code{Solution.lean}) \\
28 & Thm.~\ref{thm:neutral}(3) & \code{canonical_decay} & Coordinatewise monotonicity and spatial decay of \(F(z) - m^2\) (\code{Solution.lean}) \\
29 & Thm.~\ref{thm:neutral}(3) & \code{canonical_moments} & Uniform upper bounds on all even local occupation moments (\code{Solution.lean}) \\
30 & Thm.~\ref{thm:neutral}(3) & \code{canonical_density} & Joint local density-density limit and planar sum bound (\code{Solution.lean}) \\
31 & Thm.~\ref{thm:boundary}(3) & \code{boundary_current} & Ceiling \(\limsup Y_L/t \le C(v^{-1/4800} + m^{1/2400})\) and \(m=0\) vanishing as \(v \to \infty\) (\code{Solution.lean}) \\
32 & Thm.~\ref{thm:boundary}(3) & \code{thin_ordered_band} & Band \([p, r)\) with arbitrarily small \(\limsup Y_L/t < \varepsilon_0\) inside ordered phase (\code{Solution.lean}) \\
33 & Thm.~\ref{thm:boundary}(2) & \code{canonical_spectrum} & Basis-independent current spectral measure limit on \(C([0,1])\) (\code{Solution.lean}) \\
34 & Thm.~\ref{thm:boundary}(2) & \code{current_endpoint} & Locally uniform limit of \(Y_L + \mathcal{H}_L\) and upper semicontinuous low-frequency weight \(B\) (\code{Solution.lean}) \\
35 & Prop.~\ref{prop:histories}(1) & \code{canonical_events} & Compact-uniform limits of multi-time local occupation expectations (\code{Solution.lean}) \\
36 & Prop.~\ref{prop:histories}(1) & \code{canonical_ergodicity} & Vanishing spatial variance of translates (full torus and post-limit expanding cube) (\code{Solution.lean}) \\
37 & Prop.~\ref{prop:histories}(1) & \code{canonical_concentration} & Exponential concentration \(\le 2\ee^{-c L^3}\) of full-torus averages of fixed-cube translates (\code{Solution.lean}) \\
38 & Prop.~\ref{prop:histories}(1) & \code{canonical_history} & Super-polynomial concentration of multi-time occupation schedule averages (\code{Solution.lean}) \\
39 & Prop.~\ref{prop:histories}(1) & \code{canonical_jumps} & Super-polynomial concentration for uncapped window jump-list tests (\code{Solution.lean}) \\
40 & Prop.~\ref{prop:histories}(2) & \code{canonical_supply} & Exponential suppression of under-populated disjoint lattice cubes (\code{Solution.lean}) \\
41 & Prop.~\ref{prop:histories}(3) & \code{canonical_long_mass} & Super-polynomial concentration of \(M_L/L^3\) near \(1\) on compact \([a,b]\) (\code{Solution.lean}) \\
42 & Prop.~\ref{prop:histories}(3) & \code{canonical_segments} & Lower bound \(\E[\E_{\mathrm{mark}}[A_E + 2M_E]] \ge v^{1-\varepsilon} L^3\) for \(q \le m \le L\) (\code{Solution.lean}) \\
43 & \S\ref{subsec:rev-negative} & \code{canonical_diagonal} & Uniform lower bound \(Y_L + K_L \ge t v^{-\varepsilon}\) on compact \([a,b]\) (\code{Drag/RingOrdered.lean}) \\
44 & \S\ref{subsec:rev-negative} & \code{ordered_negative} & Finite-volume negative-drag band \([p,q]\) (\(D_L < -(7/16)t v^{-\varepsilon}\)) (\code{Drag/RingOrdered.lean}) \\
45 & Thm.~\ref{thm:weak-joint}(2) & \code{uniform_quadratic} & Uniform lower bound \(c t \sqrt{v}\) on right \(g^2\) drag coefficient for \(L \ge 2\sqrt{v}\) (\code{Drag/CoeffUniform.lean}) \\
46 & Thm.~\ref{thm:weak-joint}(3) & \code{common_temperature} & Fixed-temperature finite-volume sign reversal into fixed negative band \([p,q]\) (\code{Drag/CoeffCommon.lean}) \\
47 & Thm.~\ref{thm:weak-joint}(2) & \code{quadratic_limit} & Bulk limit \(a_v \ge c\sqrt{v}\) of fixed-box right \(g^2\) drag coefficient (\code{Drag/CoeffLimit.lean}) \\
48 & \S\ref{subsec:rev-negative} & \code{canonical_counterflow} & Uniform counterflow lower bound \(K_L \ge t v^{-\varepsilon}\) on compact \([a,b]\) (\code{Drag/BondOrdered.lean}) \\
49 & \S\ref{subsec:rev-negative} & \code{connected_ordered} & Joint positivity of \(Y_L, K_L\) on \([w,q]\) with \(D_L < -(15/32)t v^{-\varepsilon}\) on \([p,q]\) (\code{Drag/BondOrdered.lean}) \\
50 & Prop.~\ref{prop:histories}(4) & \code{canonical_reconstruction} & Reconstruction of \(Y_L + K_L\) by \(\E[\E_{\mathrm{mark}}[A_E + 2M_E + T_E]]/(\beta L^3)\) within \(t L^{-1/242}\) (\code{Drag/RecordPublic.lean}) \\
51 & Prop.~\ref{prop:histories}(4) & \code{canonical_length_cut} & Independent \(m_{\mathrm{cut}}\): expected sum of squared lifted displacements on \(\abs{\cC} \le L^3/(2s)\) bounded by \(\beta t L^3/\sqrt{m_{\mathrm{cut}}}\) (\code{Drag/CarryPublic.lean}) \\
52 & Prop.~\ref{prop:histories}(4) & \code{canonical_pieces} & Simultaneous reconstruction of \(Y_L + K_L\) and \(K_L \approx \E[\E_{\mathrm{mark}}[A_E]]/(\beta L^3)\) (\code{Drag/PiecesPublic.lean}) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.03}
\setlength{\tabcolsep}{3.3pt}
\caption{Concordance Part~III: targets 53--72 in \code{comparator.json} (namespace \code{Drag}), covering joint weak-coupling limits, cycle tightness, ordinary limits, exchange-drag sign reversal, \(\theta\,\PD(1)\), and integer-length covariances (Sections~\ref{subsec:rev-negative}--\ref{sec:covariances}).}
\label{tab:concordance-3}
\begin{tabularx}{\linewidth}{@{}rl>{\raggedright\arraybackslash}p{4.25cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Manuscript & Lean declaration & Scope and primary proof file \\
\midrule
53 & Thm.~\ref{thm:weak-joint}(3) & \code{positive_window} & Explicit positive-drag window \(D_L \ge c t \sqrt{v}\,g^2\) for \(L \ge 2\sqrt{v}\) and \(g(v L^3)^3 \le c\sqrt{v}\) (\code{Drag/CloudPublic.lean}) \\
54 & Thm.~\ref{thm:weak-joint}(3) & \code{joint_quadratic} & Joint limit \(D_L/g_L^2 \to t a_v\) along every positive \(g_L = o(L^{-9})\) (\code{Drag/CloudPublic.lean}) \\
55 & Thm.~\ref{thm:weak-joint}(3) & \code{weak_stiffness} & Inverse-volume window \(g v L^3 \le c\) with \(Y_L, K_L \ge t\) and positive-drag subwindow (\code{Drag/FreePublic.lean}) \\
56 & Thm.~\ref{thm:weak-joint}(3) & \code{joint_stiffness} & Common bulk limit \(Y_L, K_L \to t s_v\) (\(2-s_v \le 2496 v^{-3/2}\)) for \(g_L L^3 \to 0\) (\code{Drag/FreePublic.lean}) \\
57 & Prop.~\ref{prop:pd}(1) & \code{canonical_length_tight} & Uniform short-cycle tightness \(m\,\E[\#\{\ell : m^{482} < \abs{\cC(\ell)} \le L^2\}] \le c L^3\) (\code{Drag/VoyagePublic.lean}) \\
58 & Prop.~\ref{prop:pd}(2) & \code{canonical_long_density} & Continuous \(\theta \in [19/20, 1-\ee^{-(1+v(6+g))}]\) and scale equivalence on \([a,b]\) (\code{Drag/InsetPublic.lean}) \\
59 & \S\ref{subsec:rev-negative} & \code{inverse_ordered} & Positive response floors on \([\tau/v, q]\) and strict negative drag \(D_L < -(15/32) t v^{-\varepsilon}\) on \([p, q]\) (\code{Drag/ThinOrdered.lean}) \\
60 & Prop.~\ref{prop:pd}(2) & \code{inverse_long_density} & Uniform long-cycle density and denominator ratio on \([\tau/v, b]\) (\code{Drag/ThinPublic.lean}) \\
61 & Prop.~\ref{prop:pd}(1) & \code{inverse_mesoscopic} & Super-logarithmic suppression of mesoscopic mass \(m < \abs{\cC} \le L^3/m\) (\code{Drag/LoftPublic.lean}) \\
62 & Thm.~\ref{thm:edge}(1) & \code{inverse_bounded} & Uniform bounds \(t v^{-\varepsilon} \le K_L \le Y_L + K_L \le t C\) on \([\tau/v, b]\) (\code{Drag/ShorePublic.lean}) \\
63 & Thm.~\ref{thm:edge}(1) & \code{inverse_counterflow_limit} & Uniform convergence \(K_L \to t\kappa_v\) to continuous \(\kappa_v \ge v^{-\varepsilon}\) on \([\tau/v, b]\) (\code{Drag/OutletPublic.lean}) \\
64 & Thm.~\ref{thm:edge}(2) & \code{inverse_drag_limit} & Uniform ordinary limits of \(Y_L, K_L, D_L\) on \([\tau/v, q]\) with negative band \([p,q]\) (\code{Drag/OrchardPublic.lean}) \\
65 & Thm.~\ref{thm:edge}(2) & \code{inverse_ordered_edge} & Jointly continuous \(m(v,g)\), edge \(r\), open region \(U\), normal band \([d, d+2]\) (\code{Drag/ArborPublic.lean}) \\
66 & Thm.~\ref{thm:weak-counterflow} & \code{weak_counterflow} & Fixed-\(u^8\) deficit \(\kappa(u^8) \le 2 - \frac{3}{4}b u^{15}\) and conditional cofinal transfer to \(D(u^8) > 0\) (\code{Drag/ChenillePublic.lean}) \\
67 & Thm.~\ref{thm:reversal} & \code{exchange_drag_reversal} & Flagship quantitative fixed-temperature sign reversal strictly inside \([w, r)\) (\code{Drag/HelmPublic.lean}) \\
68 & Prop.~\ref{prop:pd}(3) & \code{long_cycle_sample} & Finite-sample same-cycle partition law converging to \(\theta^m\) times uniform (\code{Drag/SkipperPublic.lean}) \\
69 & Thm.~\ref{thm:cov}(2) & \code{ranked_limit} & Uniform \(\ell^1\) bounded Lipschitz convergence to \(\theta\,\PD(1)\) as \(L, m \to \infty\) (\code{Drag/DavitPublic.lean}) \\
70 & Thm.~\ref{thm:cov} & \code{canonical_winding_covariance} & Unified \code{Lengths.resolved} law on compact \([a,b]\) for both deterministic scales (\code{Drag/LinnetCycles.lean}) \\
71 & Thm.~\ref{thm:cov}(5) & \code{winding_subsequence} & Uniform integer-length covariance along every subsequence \(Y_{L_n} \to y\) (\code{Drag/LinnetCluster.lean}) \\
72 & Thm.~\ref{thm:sweep} & \code{exchange_drag_sweep} & Simultaneous single-temperature reversal sweep, \(\theta\,\PD(1)\), and \code{Eq10} law (\code{Drag/LinnetSweep.lean}) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\renewcommand{\arraystretch}{1.05}
\setlength{\tabcolsep}{3.6pt}
\caption{Proof-architecture concordance mapping Sections~\ref{sec:model}--\ref{sec:covariances} to the principal implementing Lean subsystems in \code{bh-drag-lean}.}
\label{tab:proof-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.65cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Proof stage & Principal Lean modules \\
\midrule
\S\ref{sec:model} & Canonical model, finite identities, tuple positivity, exponential tails & \code{BH/Winding} (20 \code{BH/} modules), \code{Mott/} (373), \code{Winding/} (162), \code{Drag/Model}, \code{Finite}, \code{Solution.lean} \\
\S\ref{subsec:rev-order} & Midpoint regularity, canonical pressure, one-body order, spectral ceiling & \code{Drag/Tune}, \code{GrandMid}, \code{GradientBound}, \code{RowBound}, \code{PressureLimit}, \code{Probes}, \code{CommonField}, \code{OrderedEdge}, \code{CompactStiffness}, \code{CompactNarrow}, \code{MidpointCap}, \code{AtomTrace}, \code{Solution.lean} \\
\S\ref{subsec:rev-negative} & Multi-time histories, supply, arc reconstruction, folding limits, open region \(U\) & \code{Drag/Relay*} (14), \code{Drag/Ridge*} (25), \code{RingOrdered}, \code{BondOrdered}, \code{RecordPublic}, \code{CarryPublic}, \code{PiecesPublic}, \code{ThinOrdered}, \code{ShorePublic}, \code{OutletPublic}, \code{OrchardPublic}, \code{ArborMargin}, \code{ArborRegion}, \code{ArborPublic} \\
\S\ref{subsec:rev-weak} & Perturbative \(O(g^2)\) drag, tagged-particle deficit, conserved trial current, crossing & \code{Drag/CoeffUniform}, \code{CoeffCommon}, \code{CoeffLimit}, \code{CloudPublic}, \code{FreePublic}, \code{ChenillePublic}, \code{MarquisetteRead}, \code{MarquisetteSplitLimit}, \code{PaddleSweep}, \code{DeckWidth}, \code{WharfCrossing}, \code{HelmPublic} \\
\S\ref{subsec:cov-pd} & Cycle tightness, mesoscopic suppression, sampling law, \(\ell^1\) \(\theta\,\PD(1)\) limit & \code{Drag/VoyagePublic}, \code{InsetPublic}, \code{ThinPublic}, \code{LoftPublic}, \code{SkipperPublic}, \code{DavitPublic}, \code{MainsailFast} \\
\S\ref{subsec:cov-deconv} & Unit-shift smoothness, contact phase cancellation, variation reduction, unified sweep & \code{Drag/WindlassSmooth}, \code{ManilaAvailable}, \code{SiskinMiddle}, \code{GaffRegular}, \code{SiskinClosure}, \code{HalyardBoth}, \code{LapwingResolve}, \code{LinnetCycles}, \code{LinnetCluster}, \code{LinnetSweep} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\subsection{Recorded dual-kernel verification}\label{subsec:app-verif}

As recorded in \code{docs/Verification.md} and the preserved verification logs under \code{logs/} of \code{bh-drag-lean}, the complete 8,335-file formalization was verified from source on 2027-01-01~UTC on \code{x86_64} Linux using Lean~4.36.0 and Mathlib~v4.36.0 (nine pinned Lake packages, with no pre-built project \code{.lake/build}):
\begin{enumerate}
  \item \emph{Clean build and declaration audit (\code{logs/clean72.log}).} Executed inside a dedicated 16-vCPU, 32-GiB cgroup~v2 scope (6 Lake workers, \code{-j1} per module), the clean build compiled all 8,333 project modules (\code{Solution}'s 8,332 modules plus \code{Challenge}) fresh from source in 11,555~s. Printing axioms for all 72 targets (\code{Axioms.lean}, 21~s) and running the independent interface audit (\code{scripts/Interface.lean}, 51~s) inspected all 125,271 local kernel declarations (60,294 theorems and 62,343 definitions), confirmed exact agreement of all 113 named model declarations and all 72 theorem types between \code{Challenge} and \code{Solution}, and verified that every target depends solely on \code{propext}, \code{Classical.choice}, and \code{Quot.sound} with zero placeholders in any proof.
  \item \emph{Dual-kernel Lake Comparator replay.} Keeping the submitted \code{comparator.json} free of \code{external_kernels}, \code{scripts/compare.sh} ran \code{lake comparator}~\cite{LeanReference} in its sandbox with a temporary configuration invoking \code{con-ron --jobs=2 --verified} (Lean~v4.37.0-rc2 pin) alongside Lean~4.36.0's default kernel on the same exported \code{Solution} environment. Both kernels accepted all 72 targets: verified \code{con-ron} checked 135,526 exported declarations in 48.24~s and Lean's default kernel finished in 441.29~s (total Comparator stage 669.85~s; combined wall time 12,300~s, exit status~0; GNU \code{time} maximum RSS 10,368,836~KiB, zero OOM events).
  \item \emph{Advisory NanoDa replay, Verso render, and input fingerprint.} On the identical formal inputs, a separate advisory \code{nanoda_bin} + Lean Comparator replay (\code{logs/advisory72.log}, 713~s wall time; NanoDa 68.02~s) succeeded, and a separate Verso HTML render inspection of \code{Challenge.lean} (\code{logs/final-render.log}, 25~s; all 72 anchors present, largest file 4,528,809~bytes) also succeeded. All 8,335 Lean source files and the four control files (\code{lakefile.toml}, \code{lean-toolchain}, \code{lake-manifest.json}, and \code{comparator.json}) in \code{bh-drag-lean} match the verified snapshot byte-for-byte, as verified offline by running \code{scripts/check_run.py} on \code{logs/clean72.log} and \code{scripts/check_snapshot.py}, with aggregate input SHA-256
  \[
    \text{\small\code{999b2109d286dd578ce74ad2febf2a0c1c8c730daa5860c4aba16dd123fdb9fb}}.
  \]
\end{enumerate}

\par\smallskip\Needspace{5\baselineskip}
\noindent\emph{Scope of verification.}\enspace
The record above reports local \code{x86_64} Linux verification rather than hosted registry execution or independent human peer review. The mathematical exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} carries no separate machine certification beyond the Lean proof terms summarized in Tables~\ref{tab:concordance-1}--\ref{tab:concordance-3}.

\end{document}